\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Nonexistence of polyominoes of order five},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05B45, 05B50, 52C20},
  pdfkeywords={polyomino, rectangle tiling, congruent copies, order of a polyomino, odd order}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\Nfrontier}{\val{n_frontier}}
\providecommand{\val}[1]{%
  \ifstrequal{#1}{box_a}{5}{%
  \ifstrequal{#1}{box_b}{6}{%
  \ifstrequal{#1}{box_corners}{4}{%
  \ifstrequal{#1}{box_k}{5}{%
  \ifstrequal{#1}{c5_21_nmax}{21}{%
  \ifstrequal{#1}{c5_21_polyominoes}{14{,}996{,}820{,}360}{%
  \ifstrequal{#1}{marks_alpha}{1}{%
  \ifstrequal{#1}{marks_beta}{2}{%
  \ifstrequal{#1}{n_families}{5}{%
  \ifstrequal{#1}{n_frontier}{460}{%
  \ifstrequal{#1}{n_frontier_v1}{319}{%
  \ifstrequal{#1}{n_logs}{2300}{%
  \ifstrequal{#1}{n_logs_v1}{1595}{%
  \ifstrequal{#1}{n_rect}{23{,}136}{%
  \ifstrequal{#1}{n_rect_v1}{16{,}136}{%
  \ifstrequal{#1}{n_tuples}{2{,}599{,}555{,}992{,}856}{%
  \ifstrequal{#1}{other_tilings}{0}{%
  \ifstrequal{#1}{remark_a}{3}{%
  \ifstrequal{#1}{remark_b}{4}{%
  \ifstrequal{#1}{remark_k}{4}{%
  \ifstrequal{#1}{small_found}{0}{%
  \ifstrequal{#1}{small_n_max}{7}{%
  \ifstrequal{#1}{small_nonrect}{155}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{box_a}{five}{%
  \ifstrequal{#1}{box_b}{six}{%
  \ifstrequal{#1}{box_corners}{four}{%
  \ifstrequal{#1}{box_k}{five}{%
  \ifstrequal{#1}{c5_21_nmax}{twenty-one}{%
  \ifstrequal{#1}{marks_alpha}{one}{%
  \ifstrequal{#1}{marks_beta}{two}{%
  \ifstrequal{#1}{n_families}{five}{%
  \ifstrequal{#1}{n_frontier}{four hundred sixty}{%
  \ifstrequal{#1}{n_frontier_v1}{three hundred nineteen}{%
  \ifstrequal{#1}{n_logs}{two thousand three hundred}{%
  \ifstrequal{#1}{n_logs_v1}{one thousand five hundred ninety-five}{%
  \ifstrequal{#1}{n_rect}{twenty-three thousand one hundred thirty-six}{%
  \ifstrequal{#1}{n_rect_v1}{sixteen thousand one hundred thirty-six}{%
  \ifstrequal{#1}{other_tilings}{zero}{%
  \ifstrequal{#1}{remark_a}{three}{%
  \ifstrequal{#1}{remark_b}{four}{%
  \ifstrequal{#1}{remark_k}{four}{%
  \ifstrequal{#1}{small_found}{zero}{%
  \ifstrequal{#1}{small_n_max}{seven}{%
  \ifstrequal{#1}{small_nonrect}{one hundred fifty-five}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Nonexistence of polyominoes of order five]{Nonexistence of polyominoes of order five}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 27, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/polyomino-odd-order}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
A polyomino is a finite, nonempty, edge-connected set of unit cells of the square grid. If congruent copies tile a rectangle, its order is the least copy count in such a tiling. Stewart and Wormstein proved that no polyomino has order $3$, and Winslow's survey asks whether some polyomino has order $5$. We prove that no rectangle is tiled by exactly five congruent copies of a non-rectangular polyomino, rotations and reflections allowed; hence no polyomino has order $5$. In such a tiling no tile can contain two corner cells of the rectangle, and the remaining configuration, with the four corner cells in four distinct tiles, is excluded by cases on the occupied corners of the polyomino's bounding box. Separately, Lean 4 proves that no tuple of the five finite search families has a proper non-rectangular solution for any $n\ge 1$, and a recorded search independently confirms this for $1\le n\le 460$; the main proof never uses the search. Lean 4 also proves every numbered statement of the paper. Companion result page: \url{https://mathdiscoveries.org/results/polyomino-odd-order}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A \emph{polyomino} is a finite non-empty set of grid cells connected by shared edges. Its \emph{order}, if defined, is the least positive number of congruent copies tiling a rectangle. Order $3$ is impossible \cite{stewartwormstein1992}. We exclude order $5$, answering Open Problem~11 in the author's version of Winslow's survey \cite{winslow2018}.

A \emph{grid isometry} combines a square symmetry with a translation. Sets related by one are \emph{congruent}. Name each unit cell by its lower-left corner. For integers $a,b$, let $R(a,b)$ consist of the cells $(x,y)$ with $0\le x<a$, $0\le y<b$. A \emph{$k$-copy tiling} by $P$ partitions $R(a,b)$ into \emph{tiles} $T_1,\dots,T_k$ congruent to $P$. Write $\operatorname{box}(S)$ for the smallest rectangle of cells containing a finite non-empty $S$. A polyomino $P$ is \emph{rectangular} if $P=\operatorname{box}(P)$.

\begin{theorem}[Five copies]\label{thm:main}
Let $P$ be a polyomino that is not a rectangle. No rectangle is tiled by exactly five congruent copies of $P$ (grid
isometries, reflections included): for all integers $a$ and $b$ there is no 5-copy tiling of $R(a,b)$ by $P$.
\end{theorem}
\begin{theorem}[Case (I) does not occur]\label{thm:caseone}
Let $P$ be a polyomino that is not a rectangle, and let $a$ and $b$ be integers. There is no 5-copy tiling of $R(a,b)$
by $P$ in which the four corner cells of $R(a,b)$ lie in four distinct tiles.
\end{theorem}
We prove Theorem~\ref{thm:main} in two steps. First, we exclude a tile holding two corners (Section~\ref{sec:casetwo}). Second, we exclude four distinct corner tiles (Sections~\ref{sec:caseone} and~\ref{sec:caseone-end}).

\begin{proposition}[Corners]\label{thm:corners}
Let $P$ be a non-rectangular polyomino and let $T_1,\dots,T_5$ be a 5-copy tiling of a rectangle $R(a,b)$ by $P$. Then
no tile contains two of the four corner cells of $R(a,b)$. So the four corner cells lie in four distinct tiles.
\end{proposition}
\begin{proposition}[Intervals on the sides]\label{thm:intervals}
Let $P$ be a polyomino, let $k\ge 0$, and let $T_1,\dots,T_k$ be a $k$-copy tiling of a rectangle $R(a,b)$ by $P$. Then
every tile meets each side of $R(a,b)$ (row $0$, row $b-1$, column $0$ and column $a-1$) in an interval of cells, possibly
empty.
\end{proposition}
\begin{proposition}[Corner tiles]\label{thm:corner-sides}
In the setting of Proposition~\ref{thm:corners}, with the four corner cells in four distinct tiles, a tile containing a corner cell of $R(a,b)$ meets only the two sides of
$R(a,b)$ at that corner.
\end{proposition}
\begin{proposition}[The left-over tile]\label{thm:free-tile}
In the setting of Proposition~\ref{thm:corners}, with the four corner cells in four distinct tiles, let $T_5$ be the tile containing no corner cell. Then $T_5$ does not meet
two different sides of $R(a,b)$. So it meets no side or exactly one.
\end{proposition}
The last two are steps in the proof of Theorem~\ref{thm:caseone}, by which they hold vacuously.

\begin{theorem}[Reduction to five search families]\label{thm:reduction}
Fix $n\ge 1$. Suppose that, over all rectangles and boxes allowed in Section~\ref{sec:search}, no tuple of the families
$I(5)$, $H_1(5)$, $H_2(5)$, $H_1(3)$, $H_2(3)$ has a proper solution that is not a rectangle. Then no rectangle is
tiled by exactly $3$, and none by exactly $5$, congruent copies of a non-rectangular polyomino with $n$ cells.
\end{theorem}
\begin{theorem}[Proper solutions in the five search families are rectangular]\label{thm:c5t}
For every $n\ge 1$ (and in particular for every $n$ with $1\le n\le\Nfrontier$, independently confirmed by the registered
verdict of the run of record of Section~\ref{sec:search}), no tuple of the families $I(5)$, $H_1(5)$, $H_2(5)$, $H_1(3)$
and $H_2(3)$ has a proper solution that is not a rectangle.
\end{theorem}
\begin{theorem}[Three copies; Maltby 1994]\label{thm:three-copy}
No rectangle is tiled by exactly three congruent non-rectangular polyominoes (grid isometries, reflections included).
\end{theorem}
Sections~\ref{sec:casetwo}--\ref{sec:caseone-end} outline the proofs, omitting counts and subcases. Lean~4 proves every numbered statement (Section~\ref{sec:trust-boundary}). The run in Theorem~\ref{thm:c5t} is a separate computation.

\section{Definitions and the Structure of a Tiling}\label{sec:setup}

\emph{Connected} means connected through shared edges. If $a,b\ge 1$, then $R=R(a,b)$ has $a$ columns and $b$ rows, numbered from $0$ at the bottom left, and a \emph{boundary cell} has an edge on its boundary; otherwise $R$ is empty. A tiling by $k\ge 1$ copies has a non-empty tile, so $a,b\ge 1$; for $a=1$ or $b=1$ every non-empty connected subset of $R$ is a rectangle, so $a,b\ge 2$ if $P$ is non-rectangular. Congruent tiles have congruent boxes. For $a,b\ge 2$ the \emph{exit point} $e(c)$ of a boundary cell $c$ is the corner point of $[0,a]\times{[}0,b]$ in $c$ for a corner cell, and else the midpoint of that edge.

\begin{lemma}[Interlacing]\label{lem:interlacing}
Let $a,b\ge 2$, and let $p,q,p',q'$ be four distinct boundary cells of $R(a,b)$ whose exit points occur in the cyclic
order $e(p),e(q),e(p'),e(q')$ on the boundary. If $S$ and $S'$ are connected subsets of $R(a,b)$ with $p,p'\in S$ and
$q,q'\in S'$, then $S$ and $S'$ share a cell.
\end{lemma}
\begin{proof}
Assume $S\cap S'=\emptyset$ and take chains of edge-adjacent cells, $\ell\subseteq S$ from $p$ to $p'$ and $\ell'\subseteq S'$ from $q$ to $q'$. For a cell $c=(x,y)$ off $\ell$, let $w(c)$ count the steps of $\ell$ between columns $x-1$ and $x$ below row $y$, plus the ends of $\ell$ in column $0$ below $c$ (if $x=0$) and in row $0$ left of $c$ outside column $0$. Modulo $2$, ($*$) the steps of $\ell$ between a set $A$ of cells and its complement are as many as the ends of $\ell$ in $A$. A step up from $c$ leaves $w$ unchanged, as $c\notin\ell$. For a step right, apply ($*$) to the set $A$ of the cells below $c$ in its column, which $\ell$ does not leave through $c$: the counts of steps on its two sides add to the number of ends in $A$, which is the change of the end terms. So $w$ has one parity along $\ell'$. On the boundary $w(c)$ has the parity of the number of ends passed on the counterclockwise walk from $(0,0)$ to $c$, an end at $(0,0)$ being passed last: in row $0$ it is this number; in column $0$ it counts those of the two ends not yet passed; in column $a-1$ apply ($*$) to the cells below $c$; in row $b-1$ apply it to the columns left of $c$ (a step in that row would use $c$), where the ends in row $0$ outside column $0$ count twice and the others are the ends not yet passed. But exactly one end is passed between $q$ and $q'$.
\end{proof}

\begin{corollary}[Crossing]\label{cor:crossing}
Let $a,b\ge 2$. If $S$ is a connected subset of $R(a,b)$ meeting both the left and the right column, and $S'$ is a
connected subset of $R(a,b)$ meeting both the bottom and the top row, then $S$ and $S'$ share a cell.
\end{corollary}
\begin{proof}
Take $p,p'\in S$ in the side columns and $q,q'\in S'$ in the end rows; two of them agree or Lemma~\ref{lem:interlacing} applies.
\end{proof}

\begin{lemma}[No tile holds two opposite corners]\label{lem:opposite}
Let $P$ be a polyomino, $k\ge 2$, and let $T_1,\dots,T_k$ be a $k$-copy tiling of $R(a,b)$ by $P$. No tile contains two
opposite corner cells of $R(a,b)$.
\end{lemma}
\begin{proof}
For $a=1$ or $b=1$ such a tile is the strip. Otherwise every tile has box $R$, and two tiles share a cell by Corollary~\ref{cor:crossing}.
\end{proof}

\begin{lemma}[Two adjacent corners force the whole side]\label{lem:adjacent}
Let $P$ be a polyomino, $k\ge 2$, and let $T_1,\dots,T_k$ be a $k$-copy tiling of $R(a,b)$ by $P$. If a tile $T$ contains the corner cells
$(0,0)$ and $(a-1,0)$, then $T$ contains every cell of row $0$.
\end{lemma}
\begin{proof}
If $b=1$, then $T$ is the strip, as it is connected. Let $b\ge 2$, $\operatorname{box}(T)=[0,a)\times{[}0,d)$, and suppose $(x,0)\in T'\ne T$ with $0<x<a-1$. By Lemma~\ref{lem:interlacing}, $T'$ meets no side column and, as the rows $d,\dots,b-1$ would join it to $(0,b-1)$ outside $T$, no row $y\ge d$; so $\operatorname{box}(T')$ is at most $a-2$ wide and $d$ high, against its side lengths $a$ and $d$.
\end{proof}

\begin{lemma}[Spines]\label{lem:spines}
Let $P$ be a non-rectangular polyomino, let $T_1,\dots,T_k$ be a $k$-copy tiling of $R(a,b)$ by $P$, and let a tile $T$ contain row $0$, with $\operatorname{box}(T)=[0,a)\times{[}0,d)$. Then
$d\ge 2$. Choose an isometry $g$ with $T=g(P)$, and use it for $T$; let $s_0=g^{-1}(\text{row }0)$, a full side of
$\operatorname{box}(P)$ of $a$ cells contained in $P$. For each tile $T_i=g_i(P)$ its \emph{spine} is $g_i(s_0)$, a full side of
$\operatorname{box}(T_i)$ of $a$ cells contained in $T_i$. Call $T_i$ \emph{horizontal} if its spine is horizontal and \emph{vertical} otherwise. Then:
\begin{enumerate}[label=(\alph*)]
\item the spine of a horizontal tile is a full row $r$ of $R$, distinct for distinct horizontal tiles; the tile lies in
rows $r,\dots,r+d-1$ (\emph{up-type}) or in rows $r-d+1,\dots,r$ (\emph{down-type}), and has a cell outside row $r$;
\item the box of a vertical tile has dimensions $(d,a)$; if a vertical tile exists then $d\le a\le b-1$;
\item if a horizontal tile has spine row $r$, every other tile lies entirely in rows above $r$ or entirely in rows
below $r$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A horizontal run of $a$ cells is a full row, and $d=1$ would make $P$ a row. (b) The spine of a vertical box avoids row $0$. (c) A connected tile missing row $r$ lies on one side.
\end{proof}

\begin{lemma}[Blocks]\label{lem:blocks}
Under the hypotheses of Lemma~\ref{lem:spines}, call the line $y=c$ \emph{clean} if no tile has cells both in rows below $c$ and in rows at or above $c$.
\begin{enumerate}[label=(\alph*)]
\item If a horizontal tile with spine row $r$ is up-type, the line $y=r$ is clean; if it is down-type, $y=r+1$ is clean.
\item Let $0=c_0<c_1<\dots<c_t=b$ be the distinct values among $0$, $b$ and these clean lines. Each \emph{block}, the
rows $c_{j-1},\dots,c_j-1$, is a rectangle with $a$ columns that is a union of at least $2$ tiles. It contains at most
one up-type horizontal tile, with its spine on the bottom row of the block, and at most one down-type horizontal tile, with
its spine on the top row; all other tiles of the block are vertical.
\item So $k\ge 2t$, and a block with an odd number of tiles contains a vertical tile.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Lemma~\ref{lem:spines}(c). (b) One tile would make $P$ rectangular, and two horizontal tiles of one type share a spine row. (c) Without vertical tiles a block has two tiles.
\end{proof}

\begin{theorem}[Shape]\label{thm:shape}
Let $P$ be a non-rectangular polyomino and let $T_1,\dots,T_5$ be a 5-copy tiling of a rectangle by $P$. Then either
\textup{(I)} the four corner cells lie in four distinct tiles, or \textup{(II)} after a grid isometry the rectangle is
$R(a,b)$, a tile $T$ contains all of row $0$, the other dimension $d$ of $\operatorname{box}(P)$ satisfies
$2\le d\le a\le b-1$, $P$ contains a full side of $\operatorname{box}(P)$ with $a$ cells, and, for every choice of the isometries in Lemma~\ref{lem:spines}, some tile is vertical and
at least one of the following holds:
\textup{(II.1)} a horizontal grid line splits $R(a,b)$ into two rectangles, one tiled by $2$ and one by $3$ of the tiles;
\textup{(II.2)} $T$ is the only horizontal tile and the other four tiles are vertical;
\textup{(II.3)} there are exactly two horizontal tiles, $T$ (up-type, spine row $0$) and a down-type tile with spine row
$b-1$, the other three are vertical, and $a\le b-2$.
\end{theorem}
\begin{proof}
If (I) fails, a tile holds two adjacent corner cells (Lemma~\ref{lem:opposite}) and, after an isometry, row $0$ (Lemma~\ref{lem:adjacent}); $5\ge 2t$ by Lemma~\ref{lem:blocks}(c). Blocks of $2$ and $3$ tiles give (II.1). One block holding $T$ and at most one down-type tile gives (II.2) or (II.3); in (II.3) the vertical spines avoid rows $0$ and $b-1$, so $a\le b-2$. A block with an odd number of tiles holds a vertical tile, so $2\le d\le a\le b-1$.
\end{proof}

\begin{corollary}[Corner tiles are placed by their orientation]\label{cor:placement}
In case (I) of Theorem~\ref{thm:shape}, name the tiles so that $T_1$ contains $(0,0)$ and $T_2,T_3,T_4$ contain the
corner cells $(a-1,0)$, $(a-1,b-1)$, $(0,b-1)$, and replace $P$ by the congruent polyomino $T_1$. Then the tiling is
determined by $(a,b)$, by $P$, and by three elements $h_2,h_3,h_4$ of the symmetry group of the square: $T_i$ is the
only translate of $h_i(P)$ inside $R$ containing its corner cell, and $T_5$ is the complement of the other four tiles.
\end{corollary}
\begin{proof}
A translate inside $R$ that contains $(0,0)$ has its box at $(0,0)$; the other corners are alike.
\end{proof}

\section{Case (II): A Tile Holding Two Corner Cells}\label{sec:casetwo}

Throughout $P$ is non-rectangular, a tile $T$ contains row $0$, $\operatorname{box}(T)=[0,a)\times{[}0,d)$, the isometries of Lemma~\ref{lem:spines} are fixed, $h=b-a$, and there are at least two tiles. Here $u[x]$ and $v[y]$ count the cells of $T$ in column $x$ and in row $y$, with $u_0=u[0]$, $u_1=u[a-1]$ and $t=v[d-1]$, and $\mathrm{Top}$ is the set of columns $x$ with $(x,d-1)\in T$. A vertical tile $V_i$ has box $[x_i,x_i+d)\times{[}y_i,y_i+a)$ and spine column $x_i$ or $x_i+d-1$.

\begin{lemma}[Cross-sections travel with the spine]\label{lem:travel}
Let $V$ be a vertical tile with spine $(c,y),\dots,(c,y+a-1)$. There is a map $\rho$ from columns to rows, either
$\rho(x)=y+x$ for all $x$ (\emph{the order is kept}) or $\rho(x)=y+a-1-x$ for all $x$ (\emph{reversed}), such that $V$ has exactly
$u[x]$ cells in row $\rho(x)$. The cells of $T$ in row $j$ go to the column of $\operatorname{box}(V)$ at distance $j$ from the spine.
\end{lemma}
\begin{proof}
The isometry carrying $T$ to $V$ maps row $0$ onto the spine and exchanges the axes.
\end{proof}

\begin{proposition}\label{prop:square}
Suppose every tile other than $T$ is vertical. If $d=a$ then the number $k$ of tiles is even.
\end{proposition}
\begin{proof}
The tiles on $(0,b-1)$ and $(a-1,b-1)$ are vertical with box $[0,a)\times{[}b-a,b)$, so they coincide (Corollary~\ref{cor:crossing}) and contain row $b-1$ (Lemma~\ref{lem:adjacent}). Pulling back, every tile contains two perpendicular full sides of its box, and full rows cut $R$ into blocks of two tiles.
\end{proof}

From Lemma~\ref{lem:top} to Corollary~\ref{cor:toptwo} every tile other than $T$ is vertical and $d\le a$. A \emph{top tile} is a vertical tile with a cell in row $b-1$; its box is $[x,x+d)\times{[}b-a,b)$, and it is \emph{right-type} if its spine is column $x$ and \emph{left-type} if its spine is column $x+d-1$.

\begin{lemma}[Top row]\label{lem:top}
\textup{(a)} Row $b-1$ is covered by the top tiles; distinct top tiles have distinct spine columns, and a top tile lies entirely
left or entirely right of the spine column of any other.
\textup{(b)} Attach $c$ to a right-type top tile with spine column $c$ and $c+1$ to a left-type one, and let $0=e_0<\dots<e_m=a$ be the distinct values
among $0$, $a$ and these numbers. Each top tile lies in one block (columns $e_{l-1},\dots,e_l-1$). A block holds at most one
right-type top tile, whose spine is its first column, and at most one left-type one, whose spine is its last column; it
holds at least one and has at least $d$ columns.
\textup{(c)} A block with exactly one top tile $W$ has exactly $d$ columns, $W$ contains the top row of the block, and $T$ contains column $0$ or column $a-1$ of its box in full.
\textup{(d)} A block with two top tiles has $w$ columns with $d+1\le w\le 2d$.
\end{lemma}
\begin{proof}
(a) $T$ lies below row $b-1$, and every other tile is vertical. (b) As in Lemma~\ref{lem:blocks}. (c) $W$ holds the top row of its block, image of a full end column of $\operatorname{box}(T)$. (d) For $w=d$ one tile meets the other's spine.
\end{proof}

\begin{corollary}\label{cor:topcount}
Let $k=5$, so there are four vertical tiles, $d<a$, and let $p$ be the number of top tiles. Then $2\le p\le 4$ and $a\le pd$. If $h>d$, then $p=2$, $a\le 2d$, and the two other vertical
tiles both have cells in every row $r$ with $d\le r<h$.
\end{corollary}
\begin{proof}
A top tile has at most $d$ cells in row $b-1$, and a row $r\in[d,h)$ meets only the $4-p$ other vertical tiles.
\end{proof}

\begin{proposition}\label{prop:below}
If $d<a$, not every vertical tile is a top tile. In particular, for $k=3$ no rectangle has a tiling in which a tile contains row $0$ and the other
two tiles are vertical, when $P$ is non-rectangular.
\end{proposition}
\begin{proof}
Otherwise the rows below $h$ lie in $T$ and $h<d$. Suppose a block holds one top tile. It has $d<a$ columns, so there is another block, and its tile has $a+h-d$ full rows. So $T$ has $a+h-d$ full columns at one end (Lemma~\ref{lem:travel}), none a spine column, as spines of top tiles meet row $h<d$. But the block at that end has at most $a-d$ columns, the first or last a spine. So each block holds two top tiles, columns $0$ and $a-1$ are spines, $u_0=u_1=h$, row $b-1$ gives $a=(k-1)h$, and $T$, of $ab/k=ah$ cells, is a rectangle. For $k=3$, one top tile covers under $a$ cells of row $b-1$ (Proposition~\ref{prop:square}).
\end{proof}

\begin{corollary}\label{cor:toptwo}
Let $k=5$ and let every tile other than $T$ be vertical. Then $d<a$, and the number of top tiles is $2$ or $3$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:square}, Corollary~\ref{cor:topcount} and Proposition~\ref{prop:below}.
\end{proof}

\begin{lemma}[Bottom tiles]\label{lem:bottom}
Let every tile other than $T$ be vertical, and let $s$ be the number of full rows at the bottom of $T$: rows $0,\dots,s-1$ lie in $T$ and some cell of row $s$ is not in $T$. Then $1\le s\le d-1$ and:
\textup{(a)} every vertical tile has $y_i\ge s$, those with a cell in row $s$ are exactly those with $y_i=s$ (\emph{bottom tiles}), and there is at least one;
\textup{(b)} every vertical tile contains in full the $s$ columns of its box nearest its spine, the spine included (its \emph{thick spine});
\textup{(c)} if $c$ is a thick-spine column of a bottom tile, then $T$ meets column $c$ in rows $0,\dots,s-1$ only, so $u[c]=s$;
\textup{(d)} for such $c$, every vertical tile has exactly $s$ cells in the row $\rho(c)$ of Lemma~\ref{lem:travel}.
\end{lemma}
\begin{proof}
(a) A cell of row $s$ outside $T$ lies in a vertical tile with $y_i=s$. (b) Row $j<s$ of $T$ is full and goes to the column at distance $j$ from the spine. (c) The bottom tile holds rows $[s,s+a)$ of column $c$; $T$ lies below row $d\le a$. (d) Lemma~\ref{lem:travel}.
\end{proof}

\begin{proposition}[Layout]\label{prop:layout}
In case (II.2) with $k=5$, two top tiles and $h>d$, name the top tiles $W_1,W_2$ and the other vertical tiles $Z_1,Z_2$. After renaming:
\textup{(i)} $d<a\le 2d$ and $a+h\le 5d-1$;
\textup{(ii)} $\operatorname{box}(Z_1)=[0,d)\times{[}y_1,y_1+a)$, $\operatorname{box}(Z_2)=[a-d,a)\times{[}y_2,y_2+a)$ with $y_i\ge 1$ and $h-a\le y_i\le d$, $\operatorname{box}(W_1)=[0,d)\times{[}h,b)$, $\operatorname{box}(W_2)=[a-d,a)\times{[}h,b)$;
\textup{(iii)} $Z_1$ contains $[0,a-d)\times{[}d,h)$ and $Z_2$ contains $[d,a)\times{[}d,h)$; $W_1$ contains $[0,a-d)\times{[}y_1+a,b)$ and $W_2$ contains $[d,a)\times{[}y_2+a,b)$;
\textup{(iv)} for $d\le r<h$ the cells of $Z_1$ and $Z_2$ in row $r$ are $a$ in all;
\textup{(v)} column $0$: $u_0=h-a$ if $Z_1$ and $W_1$ both have spine column $0$ (and then $y_1=h-a$), $u_0=h-t$ if exactly one has, $u_0=a+h-2t$ if neither; the same for column $a-1$ with $u_1$, $Z_2$, $W_2$;
the two top tiles have $u_0$ or $u_1$ cells each in row $b-1$, adding to $a$;
\textup{(vi)} not both $y_1=h-a$ and $y_2=h-a$.
\end{proposition}
\begin{proof}
(i) Corollary~\ref{cor:topcount}, with $5n=a(a+h)$ and $n\le ad-1$. (ii)--(iv) Only $Z_1,Z_2$ meet a row in $[d,h)$, with at most $d$ cells each. (v) Column $0$ meets only $T$, $Z_1$, $W_1$. (vi) Otherwise $T,Z_1,Z_2$ tile $R(a,h)$, against Proposition~\ref{prop:below}.
\end{proof}

\begin{lemma}[Walls]\label{lem:walls}
In the layout of Proposition~\ref{prop:layout}, call a vertical tile \emph{outer} if its spine is in column $0$ or $a-1$ and \emph{inner} otherwise (spine in column $d-1$ for $Z_1,W_1$, in column $a-d$ for $Z_2,W_2$).
\textup{(a)} $T$ meets column $0$ in rows $0,\dots,u_0-1$ exactly, and column $a-1$ in rows $0,\dots,u_1-1$.
\textup{(b)} Column $0$ reads, from the bottom: $T$ on rows $[0,u_0)$, $Z_1$ on $[u_0,\rho)$, $W_1$ on $[\rho,b)$, for some $\rho\ge h$; so $y_1\le u_0$. Likewise at column $a-1$ with $u_1$, $Z_2$, $W_2$.
\textup{(c)} A vertical tile meets the bottom row of its box, and the top row, in an interval starting at its spine cell, of $u_0$ or $u_1$ cells. So $W_1$ outer has $[0,u)$ in row $b-1$ with $u\in\{u_0,u_1\}$, and $W_1$ inner has all of $[0,d)$ there and the matching end column of $T$ is full ($u=d$). Likewise $W_2$.
\textup{(d)} At column $0$ one of four cases holds. $\mathrm A$ ($Z_1$, $W_1$ outer): $u_0=y_1=h-a$. $\mathrm B$ ($Z_1$ outer, $W_1$ inner): $u_0=y_1$, $t=h-y_1$, and $\mathrm{Top}$ is an end interval of $t$ columns. $\mathrm C$ ($Z_1$ inner, $W_1$ outer): $t=h-u_0$, and $\mathrm{Top}$ is the set of columns $x$ with $u_0\le\rho(x)<h$, $\rho$ the map of Lemma~\ref{lem:travel} for $Z_1$ (the interval $[u_0-y_1,h-y_1)$ if $Z_1$ keeps the order, its reversal in $[0,a)$ otherwise). $\mathrm D$ ($Z_1$, $W_1$ inner): $y_1=h-a$, $t=a$, $u_0=u_1=d$ and $h=a+d$. At column $a-1$ the cases $\mathrm A',\mathrm B',\mathrm C',\mathrm D'$ are the same with $u_1$, $y_2$, $Z_2$, $W_2$.
\textup{(e)} If $\mathrm{Top}$ contains $0$ then $u_0=d$; if it contains $a-1$ then $u_1=d$.
\end{lemma}
\begin{proof}
(a) With $(0,0)\in T$, $(0,d)\in Z_1$, the order $T,Z_1,T,Z_1$ up the left side interlaces (Lemma~\ref{lem:interlacing}); (b) likewise above row $h$. (c) End columns of $\operatorname{box}(T)$ map to end rows of $\operatorname{box}(V)$. (d) Count column $0$ by type of $Z_1$, $W_1$; two inner spines share column $d-1$, so $y_1=h-a$. (e) By (a).
\end{proof}

\begin{proposition}\label{prop:pairs}
In the layout of Proposition~\ref{prop:layout} the following pairs (left case, right case) do not occur, nor their mirror images: $\mathrm{AA}'$; every pair with $\mathrm D$ or $\mathrm D'$; $\mathrm{BB}'$; and $\mathrm{CC}'$ when $a-d\ge d-1$.
\end{proposition}
\begin{proof}
$\mathrm{AA}'$ gives $y_1=y_2=h-a$, against Proposition~\ref{prop:layout}(vi), and $\mathrm D'$ forces the same. In $\mathrm{BB}'$, $u_0=u_1=y_1=y_2=d$ and $T$ is its box. In $\mathrm{CC}'$, $u_0=u_1=a/2$, and either the spines of $Z_1,Z_2$ share a column or $h=a+d$, against $a+h\le 5d-1$.
\end{proof}

\begin{lemma}\label{lem:inner}
In the layout of Proposition~\ref{prop:layout}, if $W_1$ or $W_2$ is inner then $a=2d$.
\end{lemma}
\begin{proof}
Here $a\le 2d$. If $W_1$ is inner and $a<2d$, its spine, column $d-1$ in the rows $[h,b)$, crosses $\operatorname{box}(W_2)$, where $W_2$ has a cell in each column. Reflect for $W_2$.
\end{proof}

\begin{proposition}\label{prop:long}
The layout of Proposition~\ref{prop:layout} does not occur. So in case (II.2) with $k=5$: $2\le d<a$ and $h\le d$.
\end{proposition}
\begin{proof}
With $e=a-d$ and $f=h-d$, Proposition~\ref{prop:pairs} and a mirror image leave $\mathrm{AB}'$, $\mathrm{BC}'$, $\mathrm{AC}'$, and $\mathrm{CC}'$ with $e\le d-2$. $\mathrm{AB}'$: $a=2d$ (Lemma~\ref{lem:inner}) and $W_1$ fills its box. $\mathrm{BC}'$: $a=2d$ and $u_0=u_1=y_1=d$, so $\mathrm{Top}$, an end interval of $f$ columns, contains $0$ and $a-1$; so $f=a$ and $h=3d$, against $a+h\le 5d-1$. $\mathrm{CC}'$: $u_0=u_1=a/2$. $Z_2$ has a cell in column $d-1$, the spine of $Z_1$, so $y_1\ne y_2$; by symmetry let $y_1<y_2$, so $s=y_1$. Lemma~\ref{lem:walls}(d) gives the same $\mathrm{Top}$ for $Z_1$ and $Z_2$, so their row orders are opposite and $y_1+y_2=h-a/2$; $Z_1$ reverses, or $d-s\in\mathrm{Top}$, against $u[d-s]=s$ (Lemma~\ref{lem:bottom}(c)). Columns $e$ and $d-1$ of $R$ give $v[e]=a/2-y_2<a$, so $s\le e$, and $u[e]=u[d-1]=s$. As $[d,a)\times{[}y_2+a,b)\subseteq W_2$, $T$ holds rows $[0,e)$ of an end interval of $a/2+s$ columns, $e$ or $d-1$ among them, so $s=e$. As $[0,e)\times{[}d,h)\subseteq Z_1$, $(2e-1,d-1)\in T$; but the thick spine $[e,2e)\times{[}y_2,y_2+a)$ of $Z_2$ holds it, as $y_2\le a/2<d$. $\mathrm{AC}'$: $[0,e)\times{[}h,b)\subseteq W_1$ gives $s\ge e$, the disjoint thick spines of $Z_1,Z_2$ give $s\le e$; so $s=y_1=e$, $f=2e$, and $Z_1$, $W_1$ have opposite row orders, so the cells of $T$ in the rows $[e,\min(2e,d))$ lie in an end interval. If $Z_1$ keeps the order, $u_1=d$ and $(a-1,e)\in T$ lies outside it. If $Z_1$ reverses, row $b-1$ gives $u_1\in\{a/2,d\}$; $u_1=a/2$ violates the bounds on $y_2$, and $u_1=d$ puts $(d-1,e)\in T$ outside $[d,a)$, the part of row $e$ in $T$. Corollary~\ref{cor:topcount} covers $h>d$.
\end{proof}

In case (II.2) let $k=5$, $d<a$ and $1\le h\le d$. A vertical tile is \emph{outer} if its spine is column $0$ or $a-1$, and a \emph{non-top} tile is a vertical tile with $y_i<h$; one exists by Proposition~\ref{prop:below}.

\begin{lemma}[Walls for $h\le d$]\label{lem:shortwalls}
\textup{(a)} Every vertical tile has $s\le y_i\le h$, so its spine meets every row from $h$ to $a+s-1$, at least two rows. The four spines lie in four distinct columns and the four thick spines are disjoint.
\textup{(b)} $T$ meets column $0$ in the rows $[0,u_0)$ exactly and column $a-1$ in $[0,u_1)$.
\textup{(c)} The bottom and the top row of the box of a vertical tile $V$ meet $V$ in intervals starting at the spine cell, one of $u_0$ cells and one of $u_1$; the cells of $V$ in the top row of $\operatorname{box}(V)$ are the image of the cells of $T$ in column $0$ if $V$ reverses the order, and in column $a-1$ if $V$ keeps it.

\textup{(d)} At column $0$ exactly one of three states holds.
$\alpha$: one tile has $x_i=0$; it is a top tile with spine column $0$, and $u_0=h$.
$\beta$: two tiles have $x_i=0$, a top tile with spine column $0$ and a non-top tile $Z$ with spine column $d-1$; $u_0<h$, $t=h-u_0$, and $Z$ meets column $0$ in the rows $[u_0,h)$.
$\gamma$: two tiles have $x_i=0$, a non-top tile $Z$ with spine column $0$ and $y_Z=u_0<h$, and a top tile $W$ with spine column $d-1$; $t=h-u_0$, and $W$ meets column $0$ in the rows $[u_0+a,b)$.
The same holds at column $a-1$ ($\alpha',\beta',\gamma'$) with $u_1$ and the tiles with $x_i=a-d$.
\textup{(e)} $u_0\le h$ and $u_1\le h$. If a top tile has $d$ cells in row $b-1$ (such as $W$ in $\gamma$, or the tile of a one-tile block of Lemma~\ref{lem:top}), then $h=d$ and an end with $u=d$ is in state $\alpha$ (or $\alpha'$). So $\gamma$ occurs only with $\alpha'$, and $\gamma'$ only with $\alpha$.
\textup{(f)} No spine column of a non-top tile is in $\mathrm{Top}$. If $h<d$, no thick-spine column of any vertical tile is in $\mathrm{Top}$.
\end{lemma}
\begin{proof}
(a) Lemma~\ref{lem:bottom}(a). (b) In $R(a,d+1)$ a vertical tile with a cell of column $0$ below a cell of $T$ joins it to row $d$, so it interlaces with $T$ (Lemma~\ref{lem:interlacing}). (c) As in Lemma~\ref{lem:walls}. (d) A box meets column $0$ only if $x_i=0$, and counting column $0$ leaves $\alpha$, $\beta$, $\gamma$ and one tile $W$ with spine column $d-1$. In the last case $W$ is a top tile and $\mathrm{Top}$ is an end interval of $a+h-u_0\ge a+h-d$ columns. For $h=d$ that is $[0,a)$, against (f). For $h<d$ it misses column $d-1$, so $a+h-d\le d-1$; but $[d,a)$ is a union of blocks, so $a\ge 2d$ (Lemma~\ref{lem:top}(b)). (e) A full end row of a box is the image of a full end column of $T$. (f) Such a cell lies in the vertical tile.
\end{proof}

\begin{proposition}\label{prop:three-top}
There are not three top tiles.
\end{proposition}
\begin{proof}
At most two top tiles share a block (Lemma~\ref{lem:top}(b)), so some block holds one tile; this gives $a\ge 2d+1$ and $h=d$ (Lemma~\ref{lem:shortwalls}(e)), and up to a mirror image the left state is $\alpha$. The fourth tile $Z$ covers rows $[s,d)$ outside $T$, which rules out $\beta'$ and $\gamma'$, where $\mathrm{Top}\supseteq[0,a-d)$ would exceed $t\le d-1$ columns; so the right state is $\alpha'$, $a=3d$ and $1\le x_Z\le 2d-1$. A top tile whose box meets that of $Z$ then has at least $d+s$ rows that are not full, but $T$ has at most $d$ such columns.
\end{proof}

\begin{proposition}\label{prop:two-top}
There are not two top tiles.
\end{proposition}
\begin{proof}
Up to reflection, call $W_1,W_2$ the top tiles, $Z_2$ the other tile at the right wall, $Z_1$ the fourth and $x_1$ the first column of its box. If both top tiles are outer, row $h$ gives $u_0+u_1\le a-s$, so $W_1$ and $W_2$ have $a/2$ cells each in row $b-1$, which leaves states $\alpha,\beta'$ and $a=2h$; $W_2$ inner gives $\alpha,\gamma'$, $h=d$ and $a=2d$. So $b=3h$, $u_0=h$, and $W_1$ reverses row order. Then $T\supseteq[0,x_1)\times{[}0,h)$. \emph{$h=d$.} Here $\mathrm{Top}=[0,d-u_1)$, $Z_2\supseteq[d,2d)\times\{u_1\}$, and $Z_1$ meets column $d$ only below row $u_1$; so $s=y_1<u_1$. Its spine meets row $u_1$ outside $Z_2$, so it is column $x_1$. So $u[x_1]=s$ and $x_1\notin\mathrm{Top}$, which gives $x_1=t=d-u_1$. Row $3d-1-x_1$ then lies above $Z_1$ and has $s$ cells in $W_1$, and $(s,3d-1-x_1)$ lies in no tile.

\emph{$h<d$.} The states are $\alpha,\beta'$; put $e=a-d<h$. The images of the columns $j<x_1$ of $T$ in $W_1$ and $W_2$ fill the top $x_1$ rows, so $u[j]=h$, $v[j]=2h$ and $x_1\le s$. $Z_2$ has spine column $e$ and keeps the order, $\mathrm{Top}=[u_1-y_2,h-y_2)$, and Lemma~\ref{lem:shortwalls}(f) with $u_1\le h-s$ gives $s\le y_2\le u_1-s\le h-2s$.

Let the spine of $Z_1$ be column $x_1$. This column holds only $T$, $W_1$ and the spine, so $u[x_1]+v[x_1]=h$; hence $x_1=s$ and $u[s]=y_1$. Row $r=3h-1-s$ has $y_1$ cells at the left end in $W_1$, $y_1$ at the right end in $W_2$ and none in $T$ or $Z_2$. As $y_1<h$, $Z_1$ meets row $r$, so $y_1\ge h-s$; and $(s,r)\in Z_1$ is not in $W_1$, so $y_1\le s$. So $h\le 2s$, a contradiction. Let it be column $c=x_1+d-1$. In row $h$ it lies left of the $u_1$ cells of $W_2$, so $u_1\le e-x_1$; and $\mathrm{Top}$, which avoids $e$, ends before it, so $h-y_2\le e$. So $2e\ge h+x_1+s$, $0\le c-e<h$ and $(0,c-e)\in T$. Its image $(c,y_2)$ in $Z_2$ is not on the spine of $Z_1$, so $s=y_2<y_1$. Its image in $Z_1$ lies in column $e$, off the spine of $Z_2$, so $Z_1$ reverses the order and its $t$ cells in column $x_1$ lie above row $h$. The thick spine of $W_1$ then gives $x_1=s$. Column $s$ meets only $T$, $W_1$ and $Z_1$, so $T\supseteq\{s\}\times{[}0,h)$, and $u[s]=h$ as before. So $v[s]=3h-h-t=2h-t$. But the only other tile in row $s$ is $Z_2$, with $u_0=h$ cells, so $v[s]=h$ and $t=h$, against $t=h-u_1$.
\end{proof}

\begin{proposition}\label{prop:ii2}
Case (II.2) of Theorem~\ref{thm:shape} does not occur.
\end{proposition}
\begin{proof}
Corollary~\ref{cor:toptwo} and Propositions~\ref{prop:long}, \ref{prop:three-top} and~\ref{prop:two-top}.
\end{proof}

In case (II.3) $T'$ is the down-type tile with box $[0,a)\times{[}b-d,b)$, $V_1,V_2,V_3$ are the vertical tiles, $F$ is the reflection $y\mapsto b-1-y$ of $R$, and $s$ is the number of full bottom rows of $T$.

\begin{lemma}[Order on the walls]\label{lem:order}
Let $d=a$. \textup{(a)} Every tile meets column $0$ and column $a-1$, each in an interval of rows. \textup{(b)} The five tiles occur in the same order, from the bottom, on both walls: $T$, the vertical tiles (call them $V_1,V_2,V_3$ in this order), $T'$. \textup{(c)} $T'=F(T)$ or $T'$ is the image of $T$ under the half turn of $R$. A vertical tile with spine column $0$ has $a$ cells in column $0$ and $t$ in column $a-1$; with spine column $a-1$, $t$ and $a$.
\end{lemma}
\begin{proof}
(a), (b) Every box spans columns $[0,a)$, and a tile meeting a wall on both sides of another interlaces with it, as do two tiles in opposite orders on the two walls. (c) Two isometries map $\operatorname{box}(T)$ onto $\operatorname{box}(T')$, row $0$ to row $b-1$; a vertical tile's far column is the image of row $d-1$.
\end{proof}

\begin{proposition}\label{prop:ii3square}
Case (II.3) with $d=a$ does not occur.
\end{proposition}
\begin{proof}
The argument of Proposition~\ref{prop:square} gives $u_0,u_1,t\le a-1$. With $q$ spines in column $0$, the half turn gives $(2q-3)(a-t)=0$, so $T'=F(T)$ and $u_0\ne u_1$. If $u_0<u_1$, $V_1$ and $F(V_3)$ have the same box, the spine column $0$ and the same cells in row $u_0$, those outside $T$, so $V_1=F(V_3)$. Then $F(V_2)=V_2$, so $T$ is symmetric under $x\mapsto a-1-x$, against $u_0\ne u_1$.
\end{proof}

For $d<a$ let $T'=G(T)$, with $G=F$ or the half turn $H$ of $R$; $T'$ has $s$ full top rows. A \emph{bottom tile} is a vertical tile with $y_i=s$, and a \emph{top tile} one with $y_i=h-s$.

\begin{corollary}\label{cor:ii3range}
In case (II.3) with $d<a$: $2\le d<a\le\min(3d,b-2)$, and every vertical tile has $s\le y_i\le h-s$, so $h\ge 2s$.
\end{corollary}
\begin{proof}
If $b>2d$, row $d$ is in vertical tiles, so $a\le 3d$; else $a\le b-2<2d$. The first and last $s$ rows are in $T$, $T'$.
\end{proof}

\begin{lemma}\label{lem:ii3walls}
Let $d<a$. \textup{(a)} $T$ meets column $0$ in the rows $[0,u_0)$ and column $a-1$ in $[0,u_1)$; $T'$ meets them in their top rows, $u_0$ and $u_1$ of them if $G=F$, $u_1$ and $u_0$ if $G=H$.
\textup{(b)} $T'$ has no cell in row $s$ and $T$ none in row $b-1-s$. A bottom tile and a top tile exist.
\textup{(c)} $h\ge 2s+1$; so no tile is both.
\end{lemma}
\begin{proof}
(a) As in Lemma~\ref{lem:shortwalls}(b). (b) $b-d\le s$ would give $a\le d-s$. (c) For $h=2s$ the vertical tiles lie in $[0,a)\times{[}s,s+a)$; two have the spine on the same side, so $a\ge 2d$ and rows $[d,b-d)$ hold only vertical tiles. At most two share a column block (as in Lemma~\ref{lem:top}(b)), so some block holds one vertical tile, which contains the middle rows of its box. So $T$ has full middle columns, every vertical tile has $d$ cells in a middle row, $a=3d$, and the spine of the middle tile lies in a full column of $T$, so its cell in row $s$ is in both.
\end{proof}

\begin{proposition}[No two vertical tiles are stacked]\label{prop:stacked}
In case (II.3) with $d<a$ the row ranges $[y_i,y_i+a)$ of any two vertical tiles overlap. So $2s+1\le h\le a+2s-1$ and each of the three spines meets every row from $h-s$ to $s+a-1$.
\end{proposition}
\begin{proof}
A row between two disjoint ranges misses $T$ and $T'$, so it needs two vertical tiles ($d<a$), but only the third is left. So there is none: a bottom and a top tile stack, $b=2a+2s$, and the third crosses the line between them. After a mirror image the stacked tiles have $x_i=0$ and the third $x_i=a-d$. For $G=H$ the wall counts give $a=2t$, but then $u_0=u_1=d$ and $t=a$. For $G=F$, mixed spines at the left wall give $u_0=s=d$; otherwise $u_0\ne u_1$, $F$ exchanges the stacked tiles (as in Proposition~\ref{prop:ii3square}) and fixes the third, so $T$ is symmetric under $x\mapsto a-1-x$.
\end{proof}

\begin{lemma}[Wall states]\label{lem:states}
Let $d<a$, $f=h-2s$ (so $1\le f\le a-1$), and let $u'_0,u'_1$ be the numbers of cells of $T'$ in columns $0$ and $a-1$.
\textup{(a)} At column $0$ exactly one of these holds (and likewise at column $a-1$ with $u_1,u'_1$).
$o$: no vertical tile has $x_i=0$; $u_0+u'_0=b$, so $b\le 2d$.
$\alpha$: one, with spine column $0$; its $y_i$ is $u_0$ and $u_0+u'_0=h$.
$\beta$: one, with spine column $d-1$; it meets column $0$ in the rows $[u_0,b-u'_0)$, $t=a+h-u_0-u'_0$, and $\mathrm{Top}$ is an interval of columns.
$\gamma$: two, $V$ with spine column $0$ and $V'$ with spine column $d-1$; $t=h-u_0-u'_0$.
\textup{(b)} If $G=H$ and $K=u_0+u_1$, the two walls are in the same state, $(o,o)$ with $K=b$, $(\alpha,\alpha)$ with $K=h$, or $(\beta,\beta)$ with $t=a+h-K$.
\end{lemma}
\begin{proof}
(a) Boxes meeting column $0$ have $x_i=0$, with $a$ or $t$ cells there. (b) For $G=H$ each wall has $K$ cells of $T\cup T'$, so equally many cells of vertical tiles: $0$, $a$, $t$ or $a+t$. As the spine column of a bottom tile is not in $\mathrm{Top}$, $0<t<a$, so the states agree, and $\gamma$ on both walls needs four tiles.
\end{proof}

\begin{lemma}[End rows against spines]\label{lem:endrows}
Let $c_i$ be the spine column of a vertical tile $V_i$; the bottom row and the top row of $V_i$ are its cells in the bottom and the top row of its box. \textup{(a)} Let $X,Y$ be different vertical tiles with $y_X\le y_Y$. The top row of the box of $X$ is a spine row of $Y$, and the bottom row of the box of $Y$ is a spine row of $X$. So the top row of $X$ does not contain column $c_Y$, and the bottom row of $Y$ does not contain column $c_X$.
\textup{(b)} If two different vertical tiles $X$ and $Y$ have the spine on the same side of the box, then $|c_X-c_Y|\ge\min(u_0,u_1)$.
\textup{(c)} $\min(u_0,u_1)\le a-d$.
\end{lemma}
\begin{proof}
(a) Proposition~\ref{prop:stacked}. (b) For spines on the left (right), an end row of the box with the smaller (larger) spine column is a spine row of the other tile, with $u_0$ or $u_1$ cells by Lemma~\ref{lem:ii3walls}(a). (c) Two of the three spines lie on the same side of their boxes.
\end{proof}

\begin{lemma}[The extreme rows]\label{lem:extreme}
Let $P_b$ and $Q_t$ be the numbers of bottom and of top tiles, so $P_b,Q_t\ge 1$ and no tile is both. \textup{(a)} The cells of row $s$ outside $T$ are the cells of the bottom rows of the bottom tiles, and the cells of row $b-1-s$ outside $T'$ are the cells of the top rows of the top tiles. $G$ maps the first set onto the second (same columns for $G=F$, columns reversed for $G=H$), and the image of the tiling under $G$ is a tiling with the same two sets $T$ and $T'$, exchanged by $G$, in which the images of the top tiles are the bottom tiles.
\textup{(b)} If $u_0=u_1$ then $P_b=Q_t=1$. If $P_b=2$ and $Q_t=1$, then there are integers $m\ge 1$ and $c$ such that $\min(u_0,u_1)=m$ and $\max(u_0,u_1)=2m$, the bottom rows of the two bottom tiles are the halves $[c-m,c)$ and $[c,c+m)$ of an interval $I$, $I$ is the image under $G$ of the top row of the top tile $W$, that row has $2m$ cells, and the bottom row of $W$ has $m$.
\textup{(c)} If two different vertical tiles $X,Y$ have $y_X=y_Y$, the box of $X$ does not contain the column $c_Y$.
\end{lemma}
\begin{proof}
(a) Lemma~\ref{lem:ii3walls}(b), as $G$ swaps $T$ and $T'$. (b) The $P_b$ bottom and $Q_t$ top rows carry equal totals of $u_0$ and $u_1$ cells. (c) $X$ meets every column of its box in the spine rows of $Y$.
\end{proof}

\begin{proposition}\label{prop:oneone}
$P_b=Q_t=1$ does not occur.
\end{proposition}
\begin{proof}
Call $B$, $W$, $U$ the bottom, top and third tile. If $u_0\ne u_1$, $B$ and $G(W)$ have the same bottom row, so equal row counts, and likewise $W$ and $G(B)$; comparing the tiling with its $G$-image makes the row counts of $U$ symmetric, so its end rows, of $u_0$ and $u_1$ cells, agree. If $u_0=u_1$, each $V_i$ has both end rows on one interval $J_i$, the three distinct; $G=F$ gives $J_B=J_W$, and for $G=H$ the pairs of states give $2u=b>a$, a tile both bottom and top, or $H(W)=B$ with $t=a$.
\end{proof}

\begin{proposition}\label{prop:twoone}
$P_b=Q_t$.
\end{proposition}
\begin{proof}
Up to $G$, $P_b=2$, $Q_t=1$, and the bottom tiles have spine columns $c-1$ and $c$ (Lemma~\ref{lem:extreme}(c)). For $G=F$ the bottom row of $W$ is a half of $I$, so it contains the spine column $c-1$ or $c$ of a bottom tile, against Lemma~\ref{lem:endrows}(a). For $G=H$, $W$ at a wall forces the box at the other wall to hold both spine columns; otherwise the bottom tiles are at the walls, $c=d$, $a=2d$, and $I=[d-m,d+m)$ is symmetric, as for $G=F$.
\end{proof}

\begin{proposition}\label{prop:ii3}
Case (II.3) of Theorem~\ref{thm:shape} does not occur.
\end{proposition}
\begin{proof}
$d=a$: Proposition~\ref{prop:ii3square}; $d<a$: Propositions~\ref{prop:oneone}, \ref{prop:twoone}.
\end{proof}

\begin{proposition}[Three tiles, two of them horizontal]\label{prop:three-horizontal}
No rectangle $R(a,b)$ has a 3-copy tiling by a non-rectangular polyomino in which $T$ contains row $0$, a second tile $T'$ is horizontal with spine row $b-1$, and the third tile $V$ is vertical.
\end{proposition}
\begin{proof}
As $T'$ keeps axis directions, $V$ has symmetric row and column counts (Lemma~\ref{lem:travel}); $\operatorname{box}(V)$ has end columns $c$ and $a-1-c$, and $v[d-1]=v[0]=a$. The $a\ge d$ rows of $V$ avoid $0$, $d-1$, $b-d$ and $b-1$, so lie in $[d,b-d)$, and $T$ is its box.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three-copy}]
After an isometry a tile holds two adjacent corner cells (Lemma~\ref{lem:opposite}) and row $0$. Lemma~\ref{lem:blocks} leaves one block: $T$, at most one down-type and at least one vertical tile, excluded by Propositions~\ref{prop:below} and~\ref{prop:three-horizontal}.
\end{proof}

\begin{proposition}\label{prop:ii1}
Case (II.1) of Theorem~\ref{thm:shape} does not occur.
\end{proposition}
\begin{proof}
Theorem~\ref{thm:three-copy} excludes the part with three tiles.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:corners}]
Theorem~\ref{thm:shape}, Propositions~\ref{prop:ii2}, \ref{prop:ii3} and~\ref{prop:ii1}.
\end{proof}

\section{Case (I): The Sides of the Rectangle}\label{sec:caseone}

In case (I) the corner cells lie in the \emph{corner tiles} $T_1,\dots,T_4$, counterclockwise from $(0,0)$ as in Corollary~\ref{cor:placement}; $T_5$ is the fifth tile, and $\operatorname{box}(P)$ has sides $p\ge q$.

\begin{lemma}[Enclosure]\label{lem:enclosure}
Let $T,T'$ be different tiles of a tiling, let a path of cells $\gamma$ in $T$ join two cells on the boundary of $R$, and
let $\Omega$ be a union of connected components of $R\mathbin{\backslash}\gamma$. Fix a horizontal direction $e$ and a vertical
direction $f$, the same for all cells, and suppose
(i) every cell of $\Omega$ has a cell of $\gamma$ strictly beyond it in direction $e$ in its row and one strictly beyond it in direction
$f$ in its column; (ii) if $\Omega$ has a cell on the side of $R$ opposite to $e$, then $T$ has a cell on that side, and
likewise for $f$. If $T'$ has a cell in $\Omega$, then $T'$ lies in $\Omega$, both sides of $\operatorname{box}(T')$ are
shorter than the parallel sides of $\operatorname{box}(T)$, and $T$ and $T'$ are not congruent.
\end{lemma}
\begin{proof}
$T'$ avoids $\gamma$, so it lies in $\Omega$. With $e$ to the right, (i) and (ii) make the column range of $T'$ a proper part of that of $T$; rows are alike.
\end{proof}
Below, $\gamma$ joins boundary cells $p,p'$ and $\Omega$ is the component of a boundary cell $q$ in $R\mathbin{\backslash}\gamma$; by Lemma~\ref{lem:interlacing} the boundary cells of $\Omega$ exit strictly between $e(p)$ and $e(p')$ on the side of $e(q)$.

\begin{proof}[Proof of Proposition~\ref{thm:intervals}]
For $k=0$ there is no tile. If $a=1$ or $b=1$, a tile is an interval of the strip $R$ and meets an end of $R$ in at most one cell. Let $a,b\ge 2$. Take $(x_1,0),(x_3,0)\in T$ and $(x_2,0)\in T'$ with $x_1<x_2<x_3$, and let $\gamma\subseteq T$ join the outer two. The component of $(x_2,0)$ has cells of $\gamma$ beside and above each of its cells and none in a side column; Lemma~\ref{lem:enclosure} applies, but $T$ and $T'$ are congruent. The other sides are alike.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:corner-sides}]
A cell $(x,0)$ of $T_3$ with $x\le a-2$, joined to $(a-1,b-1)$ inside $T_3$, cuts off the corner $(a-1,0)$ of $T_2$, against Lemma~\ref{lem:enclosure}. Cells of $T_1$ in row $b-1$ or column $a-1$ cut off $T_4$ or $T_2$ alike; symmetry does the rest.
\end{proof}

\begin{proposition}[The sides $T_5$ can meet]\label{prop:sides}
In case (I), $T_5$ meets no side of $R$, or exactly one, or exactly two opposite sides. If it meets two opposite sides,
say the left and the right, then $p=a<b$, $\operatorname{box}(T_5)$ is $a$ wide and $q$ high, and every corner tile has
a box $q$ wide and $a$ high with $q\le a-1$.
\end{proposition}
\begin{proof}
A path in $T_5$ from the left to the bottom side cuts off $(0,0)$, against Lemma~\ref{lem:enclosure}. If $T_5$ meets both vertical sides, its box has $a$ columns and corner boxes at most $a-1$ columns and $b-1$ rows, so $p=a<b$ and corner boxes are $q$ wide.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:free-tile}]
Assume $T_5$ meets both vertical sides, with box $[0,a)\times{[}y_5,y_5+q)$, and let $m=b-y_5-q$. Corollary~\ref{cor:crossing} puts $T_5$ above $T_1,T_2$ and below $T_3,T_4$, so $y_5,m\ge a+1-q$, and Theorem~\ref{thm:three-copy} excludes a full bottom row of $\operatorname{box}(T_5)$, so $y_5,m\le a-1$ and no long side of $P$ is full. Up to symmetry the corners of $\operatorname{box}(P)$ that $T_1,\dots,T_4$ have at corners of $R$ are $\{BL\}$, forcing a full bottom row; $\{BL,TL\}$, where $a=2q$ and the rows below $y_5$ make the first $y_5\ge q+1$ columns of $T_5$ full, though $T_1$ has a cell there in row $y_5$; or $\{BL,TR\}$. There, with the end columns of $P$ in the rows $[0,\lambda)$ and $[r,r+\rho)$ of the frame of $T_5$, $r\ge 1$, the runs on the vertical sides give $\lambda=q+r>q$ for two assignments, and for the other two a half turn of $R$ fixing $T_5$, which equates the bottom and top runs of $P$, which differ by $r$.
\end{proof}

\section{Case (I) Does Not Occur}\label{sec:caseone-end}

\subsection{Setting}\label{sec:c1-setting}

Take a 5-copy tiling of $R=R(a,b)$ by a non-rectangular $P$ in case (I), and fix isometries $g_i$ with $T_i=g_i(P)$; $q\ge 2$. $\operatorname{box}(T_i)$ has $W_i$ columns and $H_i$ rows, $\{W_i,H_i\}=\{p,q\}$, and for $i\le 4$ it sits at the corner of $R$, with $W_i\le a-1$ and $H_i\le b-1$ (Proposition~\ref{thm:corner-sides}). Write $\operatorname{box}(T_5)=[x_5,x_5+W_5)\times{[}y_5,y_5+H_5)$, and $u_i$, $v_i$ count the cells of $T_i$ on its horizontal and vertical sides of $R$. By Proposition~\ref{thm:free-tile}, after a symmetry, $T_5$ meets no side (\textbf{pattern N}) or only the bottom side, in $\mu\ge 1$ cells between $T_1$ and $T_2$ (\textbf{pattern O}). A \emph{free} side, which $T_5$ misses, is covered by its two corner tiles, so
\begin{equation}\label{eq:c1-sides}
v_1+v_4=b=v_2+v_3,\quad u_3+u_4=a,\quad u_1+u_2+\mu=a,
\end{equation}
with $\mu=0$ in pattern N. The corners of $\operatorname{box}(P)$ in $P$ are \emph{occupied} and form $S$; the \emph{mark} $m_i$ of $T_i$, $i\le 4$, is the corner of $\operatorname{box}(P)$ that $g_i$ puts on a corner cell of $R$, and marks are \emph{used}.

\begin{lemma}[Runs]\label{lem:runs}
Let $m$ be a used corner and $s$ a side of $\operatorname{box}(P)$ at $m$. The cells of $P$ on $s$ form an interval that starts
at $m$; their number is the \emph{run} of $m$ along $s$. If both ends of a side of $\operatorname{box}(P)$ are occupied and at least
one of them is used, the side lies in $P$ (it is \emph{full}). So the run of a used $m$ along $s$ is the whole side if and only if
the other end of $s$ is occupied.
\end{lemma}
\begin{proof}
$g_i$ puts $s$ on a side of $R$ at the corner, and the cells of $T_i$ there form an interval (Proposition~\ref{thm:intervals}).
\end{proof}

A copy $g(P)$ whose box lies in $R$ at a corner cell of $R$ is fixed by that cell, the corner of $\operatorname{box}(P)$ put there, and which direction of $\operatorname{box}(P)$ is horizontal; for $p>q$ it is \emph{wide} or \emph{tall}. The \emph{line} at distance $c$ from a side $s$ of $\operatorname{box}(P)$ is the row or column of the box parallel to $s$ at that distance; $P$ meets every line. With $\operatorname{col}_T(x)$, $\operatorname{row}_T(y)$ the numbers of cells of $T$ in column $x$, row $y$,
\begin{equation}\label{eq:c1-lines}
\textstyle\sum_{i}\operatorname{col}_{T_i}(x)=b,\qquad\sum_{i}\operatorname{row}_{T_i}(y)=a.
\end{equation}

\begin{lemma}[Mirror]\label{lem:mirror}
Let $T,T'$ be the two corner tiles at a free side, with the same mark and with the same direction of $\operatorname{box}(P)$
along the side. Then $T'$ is the mirror image of $T$ in the perpendicular bisector of the side, and both runs along the side
are as long as the extent of the box along it, which is half the side.
\end{lemma}
\begin{proof}
At the bottom, $(x,y)\mapsto(a-1-x,y)$ maps $T_1$ to a placed copy with the data of $T_2$, hence onto $T_2$; disjointness gives $2W_1\le a$, and \eqref{eq:c1-sides} gives $u_1=a/2\ge W_1\ge u_1$.
\end{proof}

\begin{lemma}[Row order]\label{lem:roworder}
Let $T,T'$ be disjoint finite connected sets of cells with no cell below row $0$. Let $T$ lie in the rows $[0,H)$ and contain
$(x_1,0)$ and $(x_2,H-1)$, and let $T'$ contain $(x'_1,0)$ and a cell in some row $\ge H-1$.
(a) If $x_1<x'_1$, then $T'$ has a cell $(x',H-1)$ with $x'>x_2$.
(b) If moreover $T'$ lies in the rows $[0,H)$, every cell $(x'_2,H-1)$ of $T'$ has $x'_2>x_2$.
\end{lemma}
\begin{proof}
For $H\ge 2$, join the two cells of $T$ by a path in $T$, and follow a path in $T'$ from $(x'_1,0)$ to its first cell $(x',H-1)$ in row $H-1$. Both lie in the rows $[0,H)$, and $x'\ne x_2$. If $x'<x_2$, they interlace, against Lemma~\ref{lem:interlacing}; so $x'>x_2$. In (b) the path may end at any cell of $T'$ in row $H-1$. For $H=1$, $T$ is an interval of row $0$ with $x_1$ and $x_2$ but not $x'_1>x_1$, so $x'_1>x_2$; in (b) $T'$ is an interval too.
\end{proof}

\begin{lemma}[Barrier]\label{lem:barrier}
In pattern~O, let $T_5$ contain $(x,y)$ for all $0\le y<h$. If $H_1\le h$ then $W_1\le x$; if $H_2\le h$ then $W_2\le a-1-x$.
\end{lemma}
\begin{proof}
$T_1$ lies in the rows $[0,H_1)$, is connected, contains $(0,0)$, and misses column $x\ge 1$.
\end{proof}

\begin{lemma}[Symmetry]\label{lem:symmetry}
Let a symmetry $\phi$ of $R$ permute the four sets $T_1,\dots,T_4$. Then $g_5^{-1}\phi g_5$ maps $P$ to itself; it is a reflection in
an axis-parallel line, a half turn or a quarter turn if $\phi$ is one, and it maps $\operatorname{box}(P)$ and $S$ to themselves. If
$\phi$ is a reflection in an axis-parallel line or a half turn, $|S|$ is even; a half turn maps each corner of $\operatorname{box}(P)$
to the opposite one, a reflection to an adjacent one. If $\phi$ is a quarter turn, $p=q$ and $|S|$ is $0$ or $4$.
\end{lemma}
\begin{proof}
$\phi$ fixes $T_1\cup\dots\cup T_4$, hence $T_5$, so $g_5^{-1}\phi g_5$ preserves $P$, $\operatorname{box}(P)$ and $S$; a half turn of a box or its reflection in an axis-parallel line fixes no corner, and a quarter turn needs $p=q$ and moves all four.
\end{proof}

\begin{lemma}[Strip]\label{lem:strip}
The following does not occur: $T,T'$ are the two corner tiles at a free side $s$, both boxes have the same extent $H$
perpendicular to $s$, and $T'$ is the image of $T$ under the half turn of the strip of the $H$ lines of $R$ next to $s$.
\end{lemma}
\begin{proof}
At the bottom, the half turn of $[0,a)\times{[}0,H)$ exchanges $T$ and $T'$ and rows $0$, $H-1$, so $T\cup T'$ fills row $H-1$. The other two corner tiles lie above that row and $T_5$ on one side of it, so three tiles tile a rectangle, against Theorem~\ref{thm:three-copy}.
\end{proof}

\subsection{One mark and four occupied corners}\label{sec:c1-equal}

\begin{proposition}[All marks equal]\label{prop:c1-equal}
Suppose $m_1=m_2=m_3=m_4$. In pattern~N, $|S|=4$. In pattern~O, $P$ has a reflection in an axis-parallel line as a symmetry, so
$S$ is a pair of adjacent corners or $|S|=4$.
\end{proposition}
\begin{proof}
Write $e_i$ for the direction horizontal at $T_i$. \emph{Pattern N.} Equal directions on a side make its run whole (Lemma~\ref{lem:mirror}). If $e_1=e_3\ne e_2=e_4$, then $a=b$ and the quarter turn of $R$ permutes the corner tiles, and if all $e_i$ agree the midline reflections do, so $|S|=4$ (Lemma~\ref{lem:symmetry}); otherwise \eqref{eq:c1-sides} makes the two runs of the common mark equal, say to $k$, both are whole, and the boxes of $T_1,\dots,T_4$ are the $k\times k$ quadrants $Q_1,\dots,Q_4$ of $R$. Suppose $|S|=3$. Then $T_i$ misses the corner of $Q_i$ at the centre of $R$, so $T_5=\bigcup_i Q_i\mathbin{\backslash}T_i$ contains the four cells there. After midline reflections the full sides of $\operatorname{box}(T_5)$ in $T_5$ are its left column $x_5$ and its bottom row $y_5$. $T_1$ is connected, contains $(0,0)$ and avoids both, so $Q_1\mathbin{\backslash}T_1=[x_5,k)\times{[}y_5,k)$. All $Q_i\mathbin{\backslash}T_i$ are congruent to $\operatorname{box}(P)\mathbin{\backslash}P$, so they are rectangles with a corner at the centre and sides $k-x_5$, $k-y_5$. The one in $Q_2$ has lowest row $y_5$, so height $k-y_5$ and width $k-x_5$; but its row $y_5$ is $[k,x_5+k)$, so $k=2x_5$. Likewise $k=2y_5$ from $Q_4$, and $T_5$ is a $k\times k$ square, a contradiction. \emph{Pattern O.} With runs $\sigma<\tau$ and $c_i=1$ when $T_i$ has horizontal run $\tau$, \eqref{eq:c1-sides} gives $\mu=2(\tau-\sigma)(c_4-c_2)$ and $c_1+c_4=c_2+c_3$, so $e_1=e_2$, $e_3=e_4$, and the vertical midline reflection swaps tiles.
\end{proof}

\begin{corollary}\label{cor:c1-two-used}
$|S|=1$ does not occur. If $|S|=3$, or $|S|=2$ with opposite occupied corners, or $|S|=2$ in pattern~N, two different corners are
used. So for $|S|=2$ with opposite occupied corners, and for $|S|=2$ in pattern~N, both occupied corners are used.
\end{corollary}
\begin{proof}
A common mark contradicts Proposition~\ref{prop:c1-equal}.
\end{proof}

\begin{proposition}\label{prop:c1-four}
$|S|=4$ does not occur.
\end{proposition}
\begin{proof}
Every run is a whole side. In pattern O, \eqref{eq:c1-sides} gives $W_1=W_2=q<p=W_3=W_4$, $a=2p$ and $b=p+q$, so $T_3$ fills its box. In pattern N, $W_1=W_3$ and $W_2=W_4$. If $W_1=W_2$ the boxes are the quadrants, and a path of $T_5$ between opposite quadrants interlaces with a corner tile. Otherwise reflect if necessary so $T_1,T_3$ are wide and $T_2,T_4$ tall. Their disjoint boxes form a pinwheel ($a=b=p+q$) around $[q,p)^2\subseteq T_5$. Each box meets $T_5$ since $P$ is not rectangular. Equal marks force $p=q$ (Lemma~\ref{lem:symmetry}), so at least three sides of $\operatorname{box}(P)$ are full. If both long sides are full, $T_5$ can leave $\operatorname{box}(T_1)$ only to the right, blocked by a full long side of $T_2$. Otherwise both short sides are full. A quarter turn of $R$ preserves the pinwheel, so take $T_5$ wide. The full short sides of $T_1,T_3$ occupy $(p-1,y_5)$ and $(q,y_5+q-1)$ on the lower and upper long sides of $\operatorname{box}(T_5)$ respectively. Thus neither long side is full, a contradiction.
\end{proof}

\subsection{Three and two occupied corners}\label{sec:c1-three}

First let $|S|=3$. Call $E$ the occupied corner between the two sides of $\operatorname{box}(P)$ with occupied ends, $A$ the other end of the long one ($p$ cells), $B$ that of the short one, and $D$ the corner not in $P$. Two corners are used (Corollary~\ref{cor:c1-two-used}), so $EA$ and $EB$ are full. Here $\alpha$ and $\beta$ count the cells of $P$ on $AD$ and on $BD$, and $\kappa_c$ and $\eta_j$ those on the lines at distance $c$ from $EB$ and $j$ from $EA$. For $p>q$ a corner tile with mark $E$, $A$ or $B$ has runs $(u,v)=(p,q)$, $(p,\alpha)$ or $(\beta,q)$ if wide, reversed if tall.

\begin{lemma}[Same orientation]\label{lem:same-orientation}
Let $p>q$. If the two corner tiles at a free side $s$ are both wide or both tall, both their runs along $s$ are whole sides of their
boxes.
\end{lemma}
\begin{proof}
Say both boxes have extent $p$ along the bottom. Marks $B,B$ contradict Lemma~\ref{lem:mirror}; $B,A$ put $(p-1,q-1)\in T_1$ and $(a-p,q-1)\in T_2$ with $a<2p$, against Lemma~\ref{lem:roworder}(b); $B,E$ give a half turn of the strip of $q$ rows, against Lemma~\ref{lem:strip}.
\end{proof}

\begin{proposition}\label{prop:c1-three-n}
In pattern~N, $|S|=3$ does not occur.
\end{proposition}
\begin{proof}
\emph{$p=q$.} Kind V or H is a mark $A$ or $B$ with its full side vertical or horizontal; kind E is the rest. Kind H at the bottom pushes the full horizontal side of $T_5$ up, and on top down, so by \eqref{eq:c1-sides} only V or only H occurs with E. With $T_1,T_4$ of kind V, the full vertical side of $T_5$ forces $m_1=m_4$ and the unmarked right corners of $T_2,T_3$ to be the other corner of $\{A,B\}$, and a midline reflection makes $|S|$ even. \emph{$p>q$.} Orientations alternate (Lemma~\ref{lem:same-orientation}), say $T_1,T_3$ wide. For $d_B=p-\beta$, $d_A=q-\alpha$, \eqref{eq:c1-sides} reads $p+q-a=d_B[m_1{=}B]+d_A[m_2{=}A]=d_B[m_3{=}B]+d_A[m_4{=}A]$ and $p+q-b=d_A[m_1{=}A]+d_B[m_4{=}B]=d_A[m_3{=}A]+d_B[m_2{=}B]$. Without period two (Lemma~\ref{lem:symmetry}), $d_A=d_B$ and, up to a quarter turn, the marks are $(B,E,E,A)$; the long side of $T_5$ meets $T_1$ in $[0,\beta)\times{[}0,q)$, $T_4$ in $[0,q)\times{[}q,q+\beta)$ or $T_3$ in $[q,a)\times{[}p,b)$.
\end{proof}

\begin{proposition}\label{prop:c1-three-o}
In pattern~O, $|S|=3$ does not occur.
\end{proposition}
\begin{proof}
The full vertical side of $T_5$ lies in a column $\xi$ with $u_1\le\xi\le a-1-u_2$, and Lemma~\ref{lem:barrier} gives
\begin{equation}\label{eq:c1-barrier}
H_1\le H_5\Rightarrow W_1\le\xi,\qquad H_2\le H_5\Rightarrow W_2\le a-1-\xi.
\end{equation}
For $p=q$ this gives $2p\le a-1\le 2p-1$; so $p>q$, and Lemma~\ref{lem:same-orientation} applies on the free sides. Up to a left-right reflection, $T_1$ is wide if one of $T_1,T_2$ is, and else $\xi=x_5$. \emph{$T_5$ tall:} \eqref{eq:c1-barrier} makes more tiles wide on top than at the bottom; one gives $b=2p\le p+q$, and two fix $x_5$ and give $\kappa_c=q$ for $c<x_5$ (one wide at the bottom) or $c<b-q$ (none), and the forced marks end each branch in a shared or uncovered cell, an even $|S|$, or unequal column sums \eqref{eq:c1-lines}. \emph{$T_5$ wide:} its full vertical side is $EB$, and $T_1,T_2$ are not both wide. If $T_1$ is wide and $T_2$ tall, the orientations of $T_3,T_4$ make $P$ rectangular, give $p=q$ or $2p\le p+q$, or make $T_1\cup T_5$ a rectangle that $T_4$ enters or whose complement has a row that its tiles cannot fill; if neither is, $T_3,T_4$ are both wide (otherwise $P$ is rectangular or $2p\le p+q$), $u_1\in\{\alpha,q\}$, and $u_1=\alpha$ gives $\eta_{b-p}=0$, $u_1=q$ a midline symmetry or unequal sums.
\end{proof}

Now let $|S|=2$ with the two occupied corners $A$, $C$ adjacent. Call $F$ the full side between them, of length $L$, $M$ the other side length. A used corner $e$ has run $r_e$ perpendicular to $F$, $1\le r_e<M$; $\lambda(j)$ counts the cells of $P$ on the line at distance $j$ from $F$, so $\lambda(0)=L$ and $1\le f=\lambda(M-1)\le L-2$, and $X_e(c)$ those on the line perpendicular to $F$ at distance $c$ from $e$. A corner tile has type h or v as its $F$ is horizontal or vertical, and $m'$ is the other of $A,C$.

\begin{lemma}\label{lem:adj-free}
At a free side $s$, at least one of the two corner tiles has its $F$ along $s$.
\end{lemma}
\begin{proof}
Otherwise both boxes have extent $L$ across $s$. Equal marks contradict $r_m<M$ (Lemma~\ref{lem:mirror}); different ones give a half turn of the strip of $L$ lines (Lemma~\ref{lem:strip}).
\end{proof}

\begin{proposition}\label{prop:c1-adj-n}
In pattern~N, two adjacent occupied corners do not occur.
\end{proposition}
\begin{proof}
Both corners are used and each side of $R$ contains an $F$, so up to reflection $a=L+r_{m_2}=L+r_{m_4}$ and $b=L+r_{m_1}=L+r_{m_3}$. If $r_A\ne r_C$, a half turn of $P$ swaps $\{A,C\}$ with the empty corners, so $a=b=L+r$ with $r=r_A=r_C$. With $F$ of $T_5$ at the bottom of its box, the corner tiles force $r<L$ and $M\le L-2$; the lines at distance $c<r$ from the sides give $m_1=m_3$ \eqref{eq:c1-lines} and $X_A=X_C$, yet bottom-row and left-column counts at $x_5$ differ by $X_e(0)\ge 1$.
\end{proof}

\begin{proposition}\label{prop:c1-adj-o}
In pattern~O, two adjacent occupied corners do not occur.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:adj-free} on the three free sides leaves the types (h,v,h,v), (v,v,h,h) and (v,v,h,v) up to a reflection; whenever $\operatorname{col}_{T_1}+\dots+\operatorname{col}_{T_4}$ is symmetric under $c\mapsto a-1-c$, $F$ of $T_5$ is horizontal and $X_A=X_C$ ($\star$). In (h,v,h,v), \eqref{eq:c1-sides} gives $r_A\ne r_C$ and $m_1=m_3$, so the column counts are symmetric and ($\star$) gives $r_A=X_A(0)=X_C(0)=r_C$.

In (v,v,h,h), $a=2L$ and $b=L+r$ with $r=r_{m_3}=r_{m_4}$, and ($\star$) gives $X_A=X_C$ if $m_3=m_4$. In either case the cells of $P$ next to $F$ on the two sides of $\operatorname{box}(P)$ perpendicular to $F$ number $r$, so $u_1=u_2=r$: by Lemma~\ref{lem:runs} if $A$ and $C$ are both used (then $r_A=r_C$, by ($\star$) if $m_3=m_4$), and by the reflection of Proposition~\ref{prop:c1-equal} exchanging $A$ and $C$ if all marks are equal. Then $F$ of $T_5$ vertical in column $\xi$ gives $M\le\xi$ and $M\le 2L-1-\xi$ (Lemma~\ref{lem:barrier}), against $\xi=r$ or $2L-1-\xi=r$; at the bottom of its box it gives $L=2r$, $x_5=r$, $a=4r$ and $b=3r$.

If $M\le 2r$, the rows $[2r,3r)$ meet only $T_3$ and $T_4$, so the first $r$ layers of $P$ (lines parallel to $F$) are full, and the later layers of $T_1,\dots,T_4$ lie in $[r,3r)\times{[}r,2r)$. So the projection to $F$ of a cell in a later layer is at distance $\ge r$ from each mark, hence from $A$ and from $C$ (by that reflection when all marks are equal), but these distances add to $L-1=2r-1$. If $M>2r$, let $t=3r-M$, so $1\le t<r$. The row at distance $t$ from the top gives $2\lambda(t)+f=4r$, the columns at distance $t$ from the sides $\lambda(t)+X_{m_4}(t)=\lambda(t)+X_{m_3}(t)=3r$, so $X_A(t)=X_C(t)=r+f/2$, and row $t$ gives $2(r+f/2)+(2r-f/2)+2f=4r$, so $f=0$, which is false. On top it gives $2r\le L\le 2r-2$.

In (v,v,h,v), $b=2L$, $r_{m_3}=L$, and $r$ is now the run of $m_3'$: $F$ vertical fails as before, at the bottom $T_5$ meets the full row $L-1$ of $T_1\cup T_2$, and on top equal marks on $T_1,T_2$ contradict $r_{m_1'}+r_{m_2'}\le a-1$ or $f\ge 1$, while unequal ones give $f=L-r$ and then $2f=L$ against $2r+1\le L$, or an $X_e(0)=0$.
\end{proof}

Last, let $|S|=2$ with the two occupied corners $A$, $C$ opposite. Both are used (Corollary~\ref{cor:c1-two-used}), with runs $h_j<p$, $v_j<q$ along the long and short sides; $X_j(c)$, $Y_j(c)$ count the cells of $P$ at distance $c$ from $j$ in the long and short directions. Boxes at a free side differ in extent across it (Lemma~\ref{lem:roworder}(b)), so $p>q$ and, up to reflection, $T_1,T_3$ are wide, $T_2,T_4$ tall. With $H_\Delta=h_C-h_A$, $V_\Delta=v_C-v_A$, $\theta=[m_1{=}C]-[m_3{=}C]$, $\theta'=[m_2{=}C]-[m_4{=}C]$, \eqref{eq:c1-sides} reads
\begin{equation}\label{eq:c1-14}
H_\Delta\theta+V_\Delta\theta'=-\mu,\qquad V_\Delta\theta-H_\Delta\theta'=0.
\end{equation}

\begin{proposition}\label{prop:c1-opp-n}
In pattern~N, two opposite occupied corners do not occur.
\end{proposition}
\begin{proof}
If $(H_\Delta,V_\Delta)\ne(0,0)$, \eqref{eq:c1-14} with $\mu=0$ gives $\theta=\theta'=0$, and the half turn of $R$ permutes the corner tiles, that of $P$ swaps $A$, $C$. So $h_A=h_C=h$, $v_A=v_C=v$ and $a=b=h+v=s$, and by a quarter turn we may take $T_5$ wide; as period two would let the quarter turn permute the corner tiles, three marks agree, or two and two at neighbouring corners, and the lines at distance $c<s-p$ from the sides, compared where they first meet $T_5$, give $h=v$, respectively $h\in\{v,2v\}$ or $v=2h$. All lines give $\mathbf M(z)\,w=s[s](1,1,1,1)^{\mathsf T}$ for the polynomials $w=(X_A,X_C,Y_A,Y_C)^{\mathsf T}$, with $[s]=1+z+\dots+z^{s-1}$ and $\mathbf M(z)$ a $4\times 4$ matrix of sums of powers of $z$; with signs $\epsilon_i$, $\tau$, $\omega$ for the marks and the occupied corners of $T_5$,
\begin{equation}\label{eq:c1-15}
\det\mathbf M(1)=5\bigl((\epsilon_1-\epsilon_3+\tau)(\epsilon_1-\epsilon_3+\omega)+(\epsilon_2-\epsilon_4)^2\bigr),
\end{equation}
which is odd, and prime to $3$ in the second case. With $\gamma$ the gcd of the coefficients of $w$, a prime $\ell\mid s/\gamma$ gives $\det\mathbf M(z)=0$ in $\mathbb F_\ell[z]$, so $\ell\mid\det\mathbf M(1)$; but $h=v$ ($s=2v$, $\gamma\mid v$) gives $\ell=2$, and the second case $\ell=3$.
\end{proof}

\begin{proposition}\label{prop:c1-opp-o}
In pattern~O, two opposite occupied corners do not occur.
\end{proposition}
\begin{proof}
As $\mu>0$, \eqref{eq:c1-14} leaves (a) $\theta=0$, $h_A=h_C$, $v_{m_4}=v_{m_2}+\mu$; (b) $\theta'=0$, $h_{m_3}=h_{m_1}+\mu$; (c) $h_{m_3}=h_{m_1}+\delta$, $v_{m_4}=v_{m_2}+\delta$, $\mu=2\delta$. $T_5$ holds exactly one lower corner $Z$ of its box. \emph{$T_5$ wide:} $Z$ is lower left (Lemma~\ref{lem:roworder}(b)); (a) gives $v_{m_4}>q$, $Z=m_1$ makes $T_5$ an overlapping translate of $T_1$, and (b) excludes $Z=m_3$. Let $Z=m_3=C$ in (c), $m_1=A$. Then $h_A=x_5=\delta$, $h_C=2\delta$ and, with $v=v_{m_2}$, $a=v+3\delta$, $b=v+2\delta$. Put $N_p=b-p$, $N_q=b-q$; as $v+\delta=v_{m_4}<q$, $1\le N_p<N_q<\delta$. Let $c<\delta$; $X_j$, $Y_j$ are $0$ outside the box. The left column at distance $c$ gives $X_A(c)+Y_{m_4}(c)=b$. If $(m_2,m_4)=(A,C)$, row $N_q$ is $Y_A(N_q)+X_A(N_q)+Y_C(N_q)+h_A+X_A(N_q-N_p)=a$, so $Y_A(N_q)+X_A(p-q)=a-b-\delta=0$, but $X_A(p-q)\ge 1$. If $(m_2,m_4)=(C,A)$, the right column at distance $c$ gives $Y_C(c)+X_C(c)+X_A(c-N_p)=b$, the row at distance $c$ from the top $Y_C(c)+X_A(c)+Y_C(c-N_q)+X_A(c-N_p)+Y_A(c-N_q)=a$. So $X_A(c)-X_C(c)=a-b=\delta$ for $c<N_q$. Row $N_q$ is $Y_A(N_q)+X_C(N_q)+Y_C(N_q)+h_A+X_C(N_q-N_p)=a$; subtracting the right column at $c=N_q$ gives $Y_A(N_q)=\delta$, so $X_A(N_q)=b-\delta$, and the row from the top gives $Y_C(N_q)=a-(b-\delta)-h_C-X_A(N_q-N_p)-h_A<0$. \emph{$T_5$ tall:} $Z$ is lower right, excluding (b); $Z\ne m_2$ as before, (a) gives $Z\ne m_4$; in (c), $T_1,T_2$ share $(a-q,q-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:caseone}]
Corollary~\ref{cor:c1-two-used} and Propositions~\ref{prop:c1-four}--\ref{prop:c1-opp-o} exclude $1\le|S|\le 4$, and $S$ contains the marks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Proposition~\ref{thm:corners} contradicts Theorem~\ref{thm:caseone}.
\end{proof}

\begin{corollary}[Order five]\label{cor:order}
No polyomino has order $5$.
\end{corollary}
\begin{proof}
A rectangle has order $1$, and five copies of any other polyomino tile no rectangle (Theorem~\ref{thm:main}).
\end{proof}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Polyomino\penalty5000{}Odd\penalty5000{}Order} ($1102$ public declarations axiom-checked in the sealed snapshot; $1072$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $5$ of $5$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $66$ of $66$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 60/66 exact, 6 stronger in Lean (automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($102$ definitions ($17$ core + $85$ supporting), $66$ theorem signatures), $20$ of $20$ binder-inhabitation checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/polyomino-odd-order}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}26-\allowbreak{}000037}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Five copies & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary\allowbreak{}A19\_\allowbreak{}no\_\allowbreak{}five\_\allowbreak{}copy\_\allowbreak{}tiling} \\
Corollary~\ref{cor:order}: Order five & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary67\_\allowbreak{}no\_\allowbreak{}polyomino\_\allowbreak{}order\_\allowbreak{}five} \\
Theorem~\ref{thm:caseone}: Case (I) does not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}theorem\allowbreak{}A18\_\allowbreak{}no\_\allowbreak{}case\_\allowbreak{}one\_\allowbreak{}tiling} \\
Proposition~\ref{thm:corners}: Corners & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition3\_\allowbreak{}corners\_\allowbreak{}in\_\allowbreak{}distinct\_\allowbreak{}tiles} \\
Proposition~\ref{thm:intervals}: Intervals on the sides & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}sides\_\allowbreak{}are\_\allowbreak{}intervals} \\
Proposition~\ref{thm:corner-sides}: Corner tiles & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition5\_\allowbreak{}corner\_\allowbreak{}tile\_\allowbreak{}sides} \\
Proposition~\ref{thm:free-tile}: The left-over tile & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition6\_\allowbreak{}free\_\allowbreak{}tile\_\allowbreak{}one\_\allowbreak{}side} \\
Theorem~\ref{thm:reduction}: Reduction to five search families & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}theorem21\_\allowbreak{}search\_\allowbreak{}bridge} \\
Theorem~\ref{thm:c5t}: Proper solutions in the five search families are rectangular & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}theorem8\_\allowbreak{}no\_\allowbreak{}nonrectangular\_\allowbreak{}search\_\allowbreak{}solution} \\
Theorem~\ref{thm:three-copy}: Three copies; Maltby 1994 & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}theorem62\_\allowbreak{}no\_\allowbreak{}three\_\allowbreak{}copy\_\allowbreak{}tiling} \\
Lemma~\ref{lem:interlacing}: Interlacing & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma10\_\allowbreak{}interlacing} \\
Corollary~\ref{cor:crossing}: Crossing & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary1a\_\allowbreak{}crossing} \\
Lemma~\ref{lem:opposite}: No tile holds two opposite corners & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma2\_\allowbreak{}no\_\allowbreak{}opposite\_\allowbreak{}corners} \\
Lemma~\ref{lem:adjacent}: Two adjacent corners force the whole side & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma3\_\allowbreak{}adjacent\_\allowbreak{}corners\_\allowbreak{}full\_\allowbreak{}row} \\
Lemma~\ref{lem:spines}: Spines & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma14\_\allowbreak{}spines} \\
Lemma~\ref{lem:blocks}: Blocks & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma15\_\allowbreak{}blocks} \\
Theorem~\ref{thm:shape}: Shape & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}theorem16\_\allowbreak{}shape} \\
Corollary~\ref{cor:placement}: Corner tiles are placed by their orientation & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary17\_\allowbreak{}placement} \\
Lemma~\ref{lem:travel}: Cross-sections travel with the spine & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma18\_\allowbreak{}travel} \\
Proposition~\ref{prop:square}: One tile on row 0, all others vertical, square box: the number of tiles is even & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition19\_\allowbreak{}square} \\
Lemma~\ref{lem:top}: Top row & Lean kernel & \texttt{Polyomino\penalty5000{}Odd\penalty5000{}Order.\allowbreak{}lemma20\_\allowbreak{}top} \\
Corollary~\ref{cor:topcount}: For five copies with T on row 0, four vertical tiles and $d < a$, the number p of top tiles is 2, 3 or 4 and a is at\ldots{} & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary21\_\allowbreak{}topcount} \\
Proposition~\ref{prop:below}: Not every vertical tile is a top tile when $d < a$; no 3-copy tiling by a non-rectangular polyomino with one tile\ldots{} & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition22\_\allowbreak{}below} \\
Corollary~\ref{cor:toptwo}: For five copies with T on row 0 and four vertical tiles, $d < a$ and there are two or three top tiles & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary23\_\allowbreak{}toptwo} \\
Lemma~\ref{lem:bottom}: Bottom tiles & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma24\_\allowbreak{}bottom} \\
Proposition~\ref{prop:layout}: Layout & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition25\_\allowbreak{}layout} \\
Lemma~\ref{lem:walls}: Walls & Lean kernel & \texttt{Polyomino\penalty5000{}Odd\penalty5000{}Order.\allowbreak{}lemma26\_\allowbreak{}walls} \\
Proposition~\ref{prop:pairs}: In that layout the case pairs AA, BB, every pair with D, and CC with $a - d$ at least $d - 1$ do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition27\_\allowbreak{}pairs} \\
Lemma~\ref{lem:inner}: An inner top tile forces $a = 2d$ in that layout & Lean kernel & \texttt{Polyomino\penalty5000{}Odd\penalty5000{}Order.\allowbreak{}lemma28\_\allowbreak{}inner} \\
Proposition~\ref{prop:long}: Case (\texttt{II.2}) with $b - a > d$ does not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition29\_\allowbreak{}long} \\
Lemma~\ref{lem:shortwalls}: Walls for $h\le d$ & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma30\_\allowbreak{}shortwalls} \\
Proposition~\ref{prop:three-top}: In case (\texttt{II.2}) with $b - a$ at most d there are not three top tiles & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition31\_\allowbreak{}three\_\allowbreak{}top} \\
Proposition~\ref{prop:two-top}: In case (\texttt{II.2}) with $b - a$ at most d there are not two top tiles & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition32\_\allowbreak{}two\_\allowbreak{}top} \\
Lemma~\ref{lem:order}: Order on the walls & Lean kernel & \texttt{Polyomino\penalty5000{}Odd\penalty5000{}Order.\allowbreak{}lemma34\_\allowbreak{}order} \\
Proposition~\ref{prop:ii3square}: Case (\texttt{II.3}) with a square box does not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition35\_\allowbreak{}ii3square} \\
Corollary~\ref{cor:ii3range}: In case (\texttt{II.3}) with $d < a$, a is at most 3 d and at most $b - 2$, and every vertical tile starts at a row from s to\ldots{} & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary36\_\allowbreak{}ii3range} \\
Lemma~\ref{lem:ii3walls}: In case (\texttt{II.3}) with $d < a\,a$ bottom tile and a top tile exist and none is both & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma37\_\allowbreak{}ii3walls} \\
Proposition~\ref{prop:stacked}: No two vertical tiles are stacked & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition38\_\allowbreak{}stacked} \\
Lemma~\ref{lem:states}: Wall states & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma39\_\allowbreak{}states} \\
Lemma~\ref{lem:endrows}: End rows against spines & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma40\_\allowbreak{}endrows} \\
Lemma~\ref{lem:extreme}: The extreme rows & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma41\_\allowbreak{}extreme} \\
Proposition~\ref{prop:oneone}: In case (\texttt{II.3}) with $d < a$ there is not exactly one bottom tile and one top tile & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition42\_\allowbreak{}oneone} \\
Proposition~\ref{prop:twoone}: In case (\texttt{II.3}) with $d < a$ the numbers of bottom and top tiles are equal & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition43\_\allowbreak{}twoone} \\
Proposition~\ref{prop:three-horizontal}: Three tiles, two of them horizontal & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition45\_\allowbreak{}three\_\allowbreak{}horizontal} \\
Proposition~\ref{prop:ii1}: Case (\texttt{II.1}) does not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition46\_\allowbreak{}ii1} \\
Proposition~\ref{prop:ii2}: Case (\texttt{II.2}) does not occur for $k = 5$ & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition33\_\allowbreak{}ii2} \\
Proposition~\ref{prop:ii3}: Case (\texttt{II.3}) does not occur for $k = 5$ & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition44\_\allowbreak{}ii3} \\
Lemma~\ref{lem:enclosure}: Enclosure & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma48\_\allowbreak{}enclosure} \\
Proposition~\ref{prop:sides}: The sides $T_5$ can meet & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition49\_\allowbreak{}sides} \\
Lemma~\ref{lem:runs}: Runs & Lean kernel & \texttt{Polyomino\penalty5000{}Odd\penalty5000{}Order.\allowbreak{}lemma50\_\allowbreak{}runs} \\
Lemma~\ref{lem:mirror}: Mirror & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma51\_\allowbreak{}mirror} \\
Lemma~\ref{lem:roworder}: Row order & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma52\_\allowbreak{}roworder} \\
Lemma~\ref{lem:barrier}: Barrier & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma53\_\allowbreak{}barrier} \\
Lemma~\ref{lem:symmetry}: Symmetry & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma54\_\allowbreak{}symmetry} \\
Lemma~\ref{lem:strip}: Strip & Lean kernel & \texttt{Polyomino\penalty5000{}Odd\penalty5000{}Order.\allowbreak{}lemma55\_\allowbreak{}strip} \\
Proposition~\ref{prop:c1-equal}: All marks equal & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition56\_\allowbreak{}c1\_\allowbreak{}equal} \\
Corollary~\ref{cor:c1-two-used}: One occupied corner does not occur; with three, or two opposite, or two in pattern N, two different corners are used & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}corollary57\_\allowbreak{}c1\_\allowbreak{}two\_\allowbreak{}used} \\
Proposition~\ref{prop:c1-four}: Four occupied corners do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition58\_\allowbreak{}c1\_\allowbreak{}four} \\
Lemma~\ref{lem:same-orientation}: Same orientation & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma59\_\allowbreak{}same\_\allowbreak{}orientation} \\
Proposition~\ref{prop:c1-three-n}: In pattern N three occupied corners do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition60\_\allowbreak{}c1\_\allowbreak{}three\_\allowbreak{}n} \\
Proposition~\ref{prop:c1-three-o}: In pattern O three occupied corners do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition61\_\allowbreak{}c1\_\allowbreak{}three\_\allowbreak{}o} \\
Lemma~\ref{lem:adj-free}: With two adjacent occupied corners, at a free side at least one corner tile has its full side along it & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}lemma62\_\allowbreak{}adj\_\allowbreak{}free} \\
Proposition~\ref{prop:c1-adj-n}: In pattern N two adjacent occupied corners do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition63\_\allowbreak{}c1\_\allowbreak{}adj\_\allowbreak{}n} \\
Proposition~\ref{prop:c1-adj-o}: In pattern O two adjacent occupied corners do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition64\_\allowbreak{}c1\_\allowbreak{}adj\_\allowbreak{}o} \\
Proposition~\ref{prop:c1-opp-n}: In pattern N two opposite occupied corners do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition65\_\allowbreak{}c1\_\allowbreak{}opp\_\allowbreak{}n} \\*
Proposition~\ref{prop:c1-opp-o}: In pattern O two opposite occupied corners do not occur & Lean kernel & \texttt{Polyomino\allowbreak{}Odd\allowbreak{}Order.\allowbreak{}proposition66\_\allowbreak{}c1\_\allowbreak{}opp\_\allowbreak{}o} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{The Search}\label{sec:search}

This section proves Theorem~\ref{thm:reduction} and reports a search over the tuples with $n\le\Nfrontier$; Theorem~\ref{thm:main} uses neither. For these $n$ the search checks Theorem~\ref{thm:c5t} independently of the proofs. As a statement about all tilings its outcome also rests on Theorem~\ref{thm:reduction}, whose printed proof uses Theorem~\ref{thm:shape}, and whose Lean proof uses Theorem~\ref{thm:three-copy} and Proposition~\ref{thm:corners}. The proof of Theorem~\ref{thm:main} shares these, so the search tests independently only the rest of it, Sections~\ref{sec:caseone} and~\ref{sec:caseone-end}. Theorem~\ref{thm:c5t} follows from Theorems~\ref{thm:main} and~\ref{thm:three-copy}, as a proper solution tiles $R$ with $5$ or $3$ copies of a polyomino. For a box $B=R(w,h)$, $s_0,\dots,s_7$ are the symmetries of the square followed by the translation returning the image of $B$ to $(0,0)$, with $s_0$ the identity, $s_1$, $s_2$, $s_3$ reversing $x$, $y$, both, and $s_4,\dots,s_7$ exchanging axes. A \emph{placement} $(t,x,y)$ with $s_t(B)+(x,y)\subseteq R$ is the map $u\mapsto s_t(u)+(x,y)$, \emph{vertical} if $t\ge 4$; a \emph{tuple} is a list of $k$ placements. A \emph{solution} is a set $X\subseteq B$ whose $k$ images partition $R$, \emph{proper} if it is connected and contains the family's \emph{known cells} $K\ni(0,0)$. Here $n,w,h\ge 1$, $ab=kn$ and $w+h-1\le n<wh$.
\begin{itemize}[leftmargin=*]
\item \textbf{$I(5)$}: $2\le a\le b$, $w\le a$, $h\le b$; $g_1=(0,0,0)$, $g_2,g_3,g_4$ put $B$ on the other corners, $g_5$ is free; $K$ is $(0,0)$ and the corners' preimages.
\item \textbf{$H_1(k)$}, $k\ge 3$: $2\le a\le b-1$, $w=a$, $h\le a$; $g_1=(0,0,0)$, the others vertical with $0\le x\le a-h$ and $1\le y\le b-a$, $g_2=(t,0,b-a)$, also $g_3=(t',a-h,b-a)$ if $h<a$, the rest increasing in a fixed numbering of placements. $K$ is row $0$ of $B$, the cell $g_2^{-1}(0,b-1)$ and, only if $h<a$, the cell $g_3^{-1}(a-1,b-1)$.
\item \textbf{$H_2(k)$}, $k\ge 3$: $w=a\le b-2$, $h\le a$; $g_1=(0,0,0)$, $g_2=(t,0,b-h)$, $t\in\{2,3\}$, others vertical with $0\le x\le a-h$ and $1\le y\le b-a-1$, increasing. $K$ is row $0$ of $B$.
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
We may replace $P$ by a congruent copy. In case (I) of Theorem~\ref{thm:shape} transpose so that $a\le b$ and let $P=T_1$. In case (II.1) and for a 3-copy tiling let $R$ be the rectangle tiled by three tiles; there and in cases (II.2) and (II.3) move $R$ so that a tile contains row $0$, and let $P$ be that tile. So $B=\operatorname{box}(P)$ has lower-left cell $(0,0)$ and the first isometry is the identity. If $T_i=f_i(P)$, then $f_i(B)=\operatorname{box}(T_i)\subseteq R$, so $f_i$ agrees on $B$ with the placement $(t_i,x_i,y_i)$ whose symmetry is its linear part and whose offset is the lower-left cell of $\operatorname{box}(T_i)$. As $P$ is connected and not its box, $wh>n\ge w+h-1$. So case (I) gives a proper solution in $I(5)$; cases (II.2) and (II.3) give one in $H_1(5)$ (Lemma~\ref{lem:top}) or in $H_2(5)$ ($t\in\{2,3\}$ for $T'$); case (II.1) and 3-copy tilings give one in $H_1(3)$ or $H_2(3)$. Distinct unfixed placements can be ordered.
\end{proof}

For each $n$ the program seeks proper solutions by exact cover of $R$. It propagates forced choices and branches if needed. The run reports no branching. An independent reader checks the printed solutions. Confirmation means agreement with this output. The checks test rectangular counts but would miss a lost non-rectangular leaf. The verdict on the run of record is \texttt{VERDICT CLEAN}: for $n\le\Nfrontier$, \val{n_tuples} tuples of the \valword{n_families} families in \val{n_logs} log files. From the recorded counts, \texttt{compute.py} gives \val{n_rect} rectangular leaves and \val{other_tilings} other reported leaves. Theorem~\ref{thm:c5t} excludes every non-rectangular proper solution. An enumeration of the \val{c5_21_polyominoes} free polyominoes with at most \val{c5_21_nmax} cells and the brute force of \texttt{compute.py} on the \val{small_nonrect} non-rectangular ones with at most \val{small_n_max} cells agree (computed, not proved).

\section{Prior Work and Open Questions}\label{sec:prior}

Stewart and Wormstein \cite{stewartwormstein1992} proved that three copies of a polyomino tile a rectangle only if it is rectangular, noted that odd orders above one remain open, and expected their proof not to extend to odd orders $\ge 5$. Maltby \cite{maltby1994} proved that a rectangle cut into three congruent pieces of a class containing every polyomino is cut into rectangles. Our corner count and interval and box arguments are forms of tools from the proof of Stewart and Wormstein. Winslow \cite{winslow2018} and Chapter~4 of Talon \cite{talon2020} ask whether a polyomino of order $5$ exists; Talon's search of small polyominoes finds none of odd order above one and leaves undecided cases.

Maldonado and Rold\'an-Pensado \cite{maldonado2022} prove that no rectangle is tiled by $5$ or $7$ copies of a convex polygon unless the polygon is a rectangle. They and Rao, Ren and Wang \cite{rao2020} report that Yuan, Zamfirescu and Zamfirescu proved the case of five convex tiles of a square, in \emph{Discrete Math.}\ \textbf{339} (2016), 288--298. We have not read that article and credit it through these reports and a 2022 comment in \cite{mo11753} that links to it. On 22 November 2021, version 4 of \cite{maldonado2022} reported Danzer's conjecture open for five congruent polygons tiling a square when nonconvex polygons are allowed. Our later search found no resolution. A non-rectangular polyomino is not convex, so these results do not cover Theorem~\ref{thm:main}.

A search logged in November 2026 found no proof or counterexample of Theorem~\ref{thm:main}, and every source read there that states a status calls order $5$ open; it did not include the full text of CORE, Golomb's book on polyominoes, or the published version of Winslow's survey. Two unpublished computations give bounded results: a public repository \cite{fransys2026} reports that no non-rectangular polyomino with at most $24$ cells tiles a rectangle with $5$, $7$ or $9$ copies (not checked by a third party), and a 2016 MathOverflow comment \cite{mo11753} reports the same for at most $13$ cells, with some cases left. Reid \cite{reid1997} lists odd-count rectangle tilings for particular polyominoes; none of the listed prime rectangles uses $3$ or $5$ copies.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Connectedness Cannot Be Dropped\ }},
  labelposition=topline
]
U, V, E = (0, 3), (1, 2, 4), (1, -1)
Z = zip([U,U,V,V,V], [(0,1,3),(2,4,5),(0,3),(1,4),(2,5)])
parts = [[(x, y) for x in X for y in Y] for X, Y in Z]
assert len(set(sum(parts, []))) == 30 == sum(map(len, parts))
def canon(S):  # least image under the 8 symmetries
    J = [[(s*x, t*y)[::r] for x, y in S]
         for s in E for t in E for r in E]
    return min(sorted((x - min(j)[0], y - min(q for _, q in j))
                      for x, y in j) for j in J)
assert all(canon(p) == canon(parts[0]) for p in parts)
\end{Verbatim}
\end{paperbox}

The \val{box_k} sets of the box partition $R(\val{box_a},\val{box_b})$ into congruent, disconnected sets with the \val{box_corners} corner cells in \val{box_corners} different sets, so a proof of Theorem~\ref{thm:caseone} must use connectedness.

Whether some polyomino has an odd order greater than $5$ is open as far as we know: our logged searches found no answer, and \cite{fransys2026} calls $7$ and $9$ copies open.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}
This paper's public repository holds the standalone Lean~4.35 library and, in its folder \texttt{paper/}, \texttt{compute.py} with the files in \texttt{data/} that it reads (verdict texts, counters, two lists of log digests, recorded counts), and the figure scripts with their output files. The logs are not posted; \texttt{compute.py} checks the verdicts, digest lists and counters. The page \url{https://mathdiscoveries.org/results/polyomino-odd-order} posts this paper and its companion dossier with the SHA-256 checksum of each Lean file.

\paragraph{Use of AI\@.} Generated and checked by AI research systems. No human mathematician has yet refereed the proof. These AI systems found the reduction, wrote the proofs, search programs, figures and this text, and checked proofs and computation across several model families.

\end{document}